\documentclass[10pt,reqno]{amsart}
\usepackage{amssymb,mathtools,microtype}
\usepackage{bbold}
\usepackage{tikz}
\usetikzlibrary{decorations.markings,decorations.pathreplacing}
\usepackage[unicode,colorlinks,allcolors=blue]{hyperref}
\hypersetup{
  pdftitle={A gauge-invariant semiclassical Lieb--Thirring inequality with gradient and vorticity error terms},
  pdfauthor={Mih\'aly A. Csirik}
}
\usepackage{amsaddr}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem*{claim}{Claim}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\Rd}{\mathbb R^d}
\newcommand{\N}{\mathbb N}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\TF}{C_d^{\rm TF}}
\newcommand{\dt}{\frac{dt}{t}}
\newcommand{\eps}{\varepsilon}
\newcommand{\one}{\mathbb 1}
\newcommand{\loc}{\mathrm{loc}}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\tri}{\triangle_{\bx,\bz,\by}}
\newcommand{\perim}{L_{\bx,\bz,\by}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\bA}{\mathbf A}
\newcommand{\bB}{\mathbf B}
\newcommand{\bD}{\mathbf D}
\newcommand{\bS}{\mathbf S}
\newcommand{\ba}{\mathbf a}
\newcommand{\bb}{\mathbf b}
\newcommand{\be}{\mathbf e}
\newcommand{\bk}{\mathbf k}
\newcommand{\bK}{\mathbf K}
\newcommand{\jp}{\mathbf j^{\mathrm p}}
\newcommand{\bN}{\mathbf N}
\newcommand{\bp}{\mathbf p}
\newcommand{\bQ}{\mathbf Q}
\newcommand{\bq}{\mathbf q}
\newcommand{\bu}{\mathbf u}
\newcommand{\bv}{\mathbf v}
\newcommand{\bw}{\mathbf w}
\newcommand{\bx}{\mathbf x}
\newcommand{\by}{\mathbf y}
\newcommand{\bz}{\mathbf z}
\newcommand{\bnu}{\boldsymbol\nu}
\newcommand{\bnabla}{\boldsymbol\nabla}
\newcommand{\bDelta}{\boldsymbol\Delta}
\begin{document}
\title[A gauge-invariant semiclassical Lieb--Thirring inequality]{A gauge-invariant semiclassical\\
Lieb--Thirring inequality\\
with gradient and vorticity error terms}
\author[M.\,A. Csirik]{Mih\'aly~A.~Csirik}
\address{Department of Mathematical Sciences, Chalmers University of
Technology and the University of Gothenburg, G\"oteborg, Sweden}
\thanks{Email: \href{mailto:csirik@gmail.com}{\texttt{csirik@gmail.com}}}
\begin{abstract}
Let $\gamma$ be a fermionic one-particle density matrix on $\R^3$ with density
$\rho$, paramagnetic current $\jp$ and vorticity
$\bnu=\operatorname{curl}(\jp/\rho)$. We prove that
\[
 \begin{split}
 \Tr(-\bDelta)\gamma-\int_{\R^3}\frac{|\jp|^2}{\rho}
 \geq{}&(1-\eps)\,C_3^{\rm TF}\int_{\R^3}\rho^{5/3}\\
 &-\frac{C}{\eps}\int_{\R^3}|\bnabla\sqrt\rho|^2
 -\frac{C}{\sqrt\eps}\int_{\R^3}\rho\,|\bnu|
 \end{split}
\]
for any $0<\eps\leq1$, where $C_3^{\rm TF}=\frac35(6\pi^2)^{2/3}$ is the
Thomas--Fermi constant and $C$ is a universal constant. This is a
gauge-invariant analogue of the inequalities of Nam and of Seiringer and
Solovej. We prove a similar bound in every dimension $d\geq2$.
\end{abstract}
\maketitle

The Lieb--Thirring inequality \cite{LT1,LT2} bounds the kinetic energy of
fermions in $\Rd$ with density $\rho$ from below by a constant times
$\int_{\Rd}\rho^{1+2/d}$. Lieb and Thirring introduced it in their proof of the
stability of matter and derived it from an equivalent bound on the sum of the
negative eigenvalues of Schr\"odinger operators. The optimal constant is not
known. For $d\geq3$ they conjectured that it is the semiclassical constant of
Thomas--Fermi theory. We refer to \cite{FLaW} for an overview of the subject.
Rumin \cite{Rumin} found a direct proof that avoids the eigenvalue bound.
Frank \cite{Frank} used his method to prove the Cwikel--Lieb--Rozenblum bound
on the number of negative eigenvalues. Frank, Hundertmark, Jex and Nam
\cite{FHJN} refined the method and improved the constant obtained by Dolbeault,
Laptev and Loss \cite{DLL}. Nam \cite{Nam} showed that the constant can be taken
arbitrarily close to the semiclassical one at the expense of an error term that
involves the gradient of $\sqrt\rho$. Seiringer and Solovej \cite{SS} improved
this error term and simplified the proof by means of a continuous localization,
which we also use here. These results concern the full kinetic energy. In this
paper we study what remains after the energy of the current is subtracted.

Let $0\leq\gamma\leq\one$ be a trace-class operator on $L^2(\Rd)$ with
$\Tr(-\bDelta)\gamma<\infty$. We write
$\gamma=\sum_j\lambda_j|\varphi_j\rangle\langle\varphi_j|$ with orthonormal
eigenfunctions $\varphi_j\in H^1(\Rd)$ and eigenvalues $0<\lambda_j\leq1$,
so that $\Tr(-\bDelta)\gamma=\sum_j\lambda_j\|\bnabla\varphi_j\|_2^2$. The
density and the paramagnetic current of $\gamma$ are
\begin{equation}\label{rhoj}
 \rho=\sum_j\lambda_j|\varphi_j|^2,\qquad
 \jp=\sum_j\lambda_j\operatorname{Im}\big(\overline{\varphi_j}\,\bnabla\varphi_j\big).
\end{equation}
We are interested in the quantity
\begin{equation}\label{intrinsic}
 \Tr(-\bDelta)\gamma-\int_{\Rd}\frac{|\jp|^2}{\rho}.
\end{equation}
Multiplication of the eigenfunctions by $e^{i\xi}$ changes $\jp$ to
$\jp+\rho\bnabla\xi$ and leaves \eqref{intrinsic} unchanged whenever
$\xi\in W^{1,1}_{\loc}(\Rd;\R)$ and $\sqrt\rho\,\bnabla\xi\in L^2$.
Throughout, quotients are set equal to zero on $\{\rho=0\}$.

To specify the meaning of vorticity, put $\bv=\jp/\rho$. We define the
weighted vorticity $\rho\bnu=(\rho\,\nu_{k\ell})_{k,\ell}$ by
\begin{equation}\label{vorticity}
 \rho\,\nu_{k\ell}=2\sum_j\lambda_j
   \operatorname{Im}\big(\overline{\partial_k\varphi_j}\,\partial_\ell\varphi_j\big)
   -2(\partial_k\sqrt\rho)\,\frac{j^{\mathrm p}_\ell}{\sqrt\rho}
   +2(\partial_\ell\sqrt\rho)\,\frac{j^{\mathrm p}_k}{\sqrt\rho}
\end{equation}
and $|\bnu|=(\sum_{k<\ell}|\nu_{k\ell}|^2)^{1/2}$. By Cauchy--Schwarz,
$|\jp|^2\leq\rho\sum_j\lambda_j|\bnabla\varphi_j|^2$, so each term is
integrable and \eqref{vorticity} makes sense even if $\bv$ is not
locally integrable. In the sense of distributions the first term equals
$\partial_k j^{\mathrm p}_\ell-\partial_\ell j^{\mathrm p}_k$, since the second
derivatives cancel in the difference. In particular the definition
depends only on $\gamma$ and not on the choice of eigenfunctions. If
$\gamma$ has finite rank and smooth eigenfunctions, then
$\nu_{k\ell}=\partial_k v_\ell-\partial_\ell v_k$ wherever $\rho>0$. In particular,
$|\bnu|=|\operatorname{curl}\bv|$ in three dimensions. Like
\eqref{intrinsic}, the weighted vorticity is gauge invariant, as we show
in Section~\ref{sec:prop}. It controls part of \eqref{intrinsic}.

\begin{proposition}\label{hoprop}
Let $d\geq1$ and let $0\leq\gamma\leq\one$ be a trace-class operator on
$L^2(\Rd)$ with $\Tr(-\bDelta)\gamma<\infty$. Then its density $\rho$,
paramagnetic current $\jp$ and weighted vorticity $\rho\bnu$ satisfy
\[
 \Tr(-\bDelta)\gamma-\int_{\Rd}\frac{|\jp|^2}{\rho}
 \geq\int_{\Rd}|\bnabla\sqrt\rho|^2+\int_{\Rd}\rho\,|\bnu| .
\]
\end{proposition}

The inequality with a smaller constant in front of the vorticity term
is proved in \cite[Prop.~2.1]{CLT}. For $d=3$ the constant one is due to
\cite{ST}. Notice that $\int_{\Rd}\rho^{1+2/d}$ is finite by Sobolev
interpolation.

A lower bound on \eqref{intrinsic} by
$C_d^{\rm LT}\int_{\Rd}\rho^{1+2/d}$ with some positive constant
$C_d^{\rm LT}$ follows from the magnetic Lieb--Thirring inequality, as pointed
out in \cite{CLT} for $d=3$. Our aim is to obtain the analogue of the
bounds of Nam \cite{Nam} and Seiringer and Solovej \cite{SS} with an
almost semiclassical constant.

\begin{theorem}\label{main}
Let $d\geq 2$ and let
$\TF=4\pi\frac{d}{d+2}\Gamma(1+d/2)^{2/d}$.
For any $\gamma$ as above and any $0<\eps\leq 1$,
\begin{equation}\label{result}
 \begin{split}
 \Tr(-\bDelta)\gamma-\int_{\Rd}\frac{|\jp|^2}{\rho}
 \geq{}&(1-\eps)\TF\int_{\Rd}\rho^{1+2/d}\\
  &-C_d\,\eps^{-\max\{1,(d-1)/2\}}\int_{\Rd}|\bnabla\sqrt\rho|^2\\
  &-C_d\,\eps^{-(d-1)/4}\int_{\Rd}\rho\,|\bnu|
 \end{split}
\end{equation}
with a constant $C_d$ depending only on the dimension.
\end{theorem}

In particular, for $d=3$ the error terms in Theorem~\ref{main} are
\[
 -\frac{C_3}{\eps}\int_{\R^3}|\bnabla\sqrt\rho|^2
 -\frac{C_3}{\sqrt\eps}\int_{\R^3}\rho\,|\bnu|.
\]
The power of $\eps$ in the first term is the same as in \cite{SS}.
We do not expect the powers in Theorem~\ref{main} to be optimal.
Taking $\eps=1/2$ and using Proposition~\ref{hoprop} gives the following
consequence.

\begin{corollary}\label{lt}
Let $d\geq2$. There is a constant $c_d>0$ depending only on $d$ such that for
any $\gamma$ as above,
\[
 \Tr(-\bDelta)\gamma\geq\int_{\Rd}\frac{|\jp|^2}{\rho}
 +c_d\int_{\Rd}\rho^{1+2/d} .
\]
\end{corollary}

For comparison, there is a simple bound with the precise coefficients
of \cite[Thm.~1]{SS}. Let $\eta:\R_+\to\R$ be locally absolutely
continuous with
\begin{equation}\label{eta}
 \int_0^\infty\eta(t)^2\dt=1=\int_0^\infty\eta(t)^2t\,dt .
\end{equation}
We assume that the two integrals
\begin{equation}\label{MJ}
 \int_0^\infty\eta(t)^2 t^{d+1}dt,\qquad
 \int_0^\infty\eta'(t)^2t\,dt
\end{equation}
are finite.

\begin{theorem}\label{constant}
Let $d\geq1$, let $\gamma$ be as above, and let $\eta$ satisfy \eqref{eta} with
finite integrals \eqref{MJ}. Then
\begin{equation}\label{SS}
 \begin{split}
 \Tr(-\bDelta)\gamma-\int_{\Rd}\frac{|\jp|^2}{\rho}
 \geq{}&\TF\Big(\int_0^\infty\eta(t)^2t^{d+1}dt\Big)^{-2/d}
   \int_{\Rd}\rho^{1+2/d}\\
 &-\frac4{d^2}\int_0^\infty\eta'(t)^2t\,dt\int_{\Rd}|\bnabla\sqrt\rho|^2\\
 &-\inf_{\bA,\xi}\int_{\Rd}\rho\,|\bv-\bA-\bnabla\xi|^2 ,
 \end{split}
\end{equation}
where $\bA$ runs over real linear vector fields and
$\xi\in W^{1,1}_{\loc}(\Rd;\R)$. The last term can be omitted if
$\bv$ admits a locally integrable extension from $\{\rho>0\}$ with constant
distributional curl on $\Rd$, and always if $d=1$.
\end{theorem}

The extension condition is significant since \eqref{vorticity} alone does not record
circulations around holes in the support of $\rho$. With the choice
\[
 \eta(t)=(\pi\eps)^{-1/4}
   \exp\big(-(\eps/2+\ln t)^2/(2\eps)\big)
\]
of \cite{SS}, the first two terms on the right side in Theorem~\ref{constant} become
\[
 \TF e^{-\eps(1+d/2)}\int_{\Rd}\rho^{1+2/d}
 -\frac{2}{d^2\eps}\int_{\Rd}|\bnabla\sqrt\rho|^2 .
\]

\begin{remark}
Theorem~\ref{main} also holds if only the covariant kinetic energy
\[
 \Tr(\bD_{\bA}\gamma \bD_{\bA})=\sum_j\lambda_j\|\bD_{\bA}\varphi_j\|_2^2
\]
is finite, with $\bA\in L^2_{\loc}(\Rd;\R^d)$ and
$\bD_{\bA}\varphi_j=-i\bnabla\varphi_j-\bA\varphi_j$ defined
distributionally. In this case replace $\Tr(-\bDelta)\gamma$ by
$\Tr(\bD_{\bA}\gamma \bD_{\bA})$ and $\jp$ by
$\mathbf j_{\bA}=\sum_j\lambda_j\operatorname{Re}
\big(\overline{\varphi_j}\,\bD_{\bA}\varphi_j\big)$ in Theorem~\ref{main}, and
replace $\partial_k\varphi_j$ by $(\partial_k-iA_k)\varphi_j$ and $\jp$ by
$\mathbf j_{\bA}$ in \eqref{vorticity}. For smooth data $\bnu$ is then the
curl of $\bA+\mathbf j_{\bA}/\rho$ on $\{\rho>0\}$.
\end{remark}

\subsection*{Acknowledgments}
The author has received funding from the ERC-2021-STG under grant agreement
No.~101041487 REGAL.

\subsection*{AI disclosure}
The author made substantial use of the LLMs GPT-6.3 Astra (OpenAI) and Claude
Opus 5.5 and 5.6 (Anthropic) in the preparation of this work, including the
development of the proofs, writing and making figures. The author has checked all the proofs by
hand, and takes full responsibility for the content of the article.

\subsection*{Lean formalization}
Proposition~\ref{hoprop}, Theorem~\ref{main}, Corollary~\ref{lt},
Theorem~\ref{constant} and the Remark above have been formalized in Lean~4 with
Mathlib, with the help of the same AI tools. The project is contained in the
directory \texttt{lean} of the repository of this
paper\footnote{\url{https://github.com/xyzw/lt_gauge}}. The formal proofs are complete
and use only the standard axioms of Lean. They verify the statements of these
results, but differ from the proofs given here in some steps.

\section{\texorpdfstring{Proof of Proposition~\ref{hoprop}}{Proof of Proposition 1}}\label{sec:prop}

For a real vector field $\ba$ we write
\[
 \bD_{\ba}=-i\bnabla-\ba,\qquad D_{\ba,k}=-i\partial_k-a_k\quad(1\leq k\leq d)
\]
for the covariant derivative and its components, and call
\[
 \Tr(\bD_{\ba}\gamma \bD_{\ba})=\sum_j\lambda_j\|\bD_{\ba}\varphi_j\|_2^2
\]
the covariant kinetic energy of $\gamma$. If $\sqrt\rho\,\ba\in L^2$, it
is finite, and expanding the squares gives
\begin{equation}\label{covkin}
 \Tr(\bD_{\ba}\gamma \bD_{\ba})
 =\Tr(-\bDelta)\gamma-2\int_{\Rd}\ba\cdot\jp+\int_{\Rd}\rho\,|\ba|^2 .
\end{equation}
The functions $\varphi_j/\sqrt\rho$ satisfy
$\sum_j\lambda_j|\varphi_j/\sqrt\rho|^2=1$ on $\{\rho>0\}$, and we put
\[
 \sqrt\rho\,\bD_{\bv}(\varphi_j/\sqrt\rho)
 =\bD_{\bv}\varphi_j+i\varphi_j\bnabla\sqrt\rho/\sqrt\rho ,
\]
which is the product rule wherever $\rho$ is differentiable and positive.
By the definition of $\bv$,
\begin{equation}\label{orth}
 \sum_j\lambda_j\overline{\varphi_j}\,\bD_{\bv}(\varphi_j/\sqrt\rho)=0 .
\end{equation}
Expanding the products in \eqref{vorticity} and using \eqref{orth}, one
finds
\begin{equation}\label{covariant}
 \rho\,\nu_{k\ell}=2\rho\sum_j\lambda_j\operatorname{Im}
   \Big(\overline{D_{\bv,k}(\varphi_j/\sqrt\rho)}\,
        D_{\bv,\ell}(\varphi_j/\sqrt\rho)\Big).
\end{equation}
Multiplication of the eigenfunctions by $e^{i\xi}$ replaces $\bv$ by
$\bv+\bnabla\xi$ and $\bD_{\bv}(\varphi_j/\sqrt\rho)$ by
$e^{i\xi}\bD_{\bv}(\varphi_j/\sqrt\rho)$. Hence the weighted vorticity is
gauge invariant.

We now prove Proposition~\ref{hoprop}. We first show that
\begin{equation}\label{HO}
 \begin{split}
 \Tr(-\bDelta)\gamma-\int_{\Rd}\frac{|\jp|^2}{\rho}
 &=\Tr(\bD_{\bv}\gamma \bD_{\bv})\\
 &=\int_{\Rd}|\bnabla\sqrt\rho|^2
   +\int_{\Rd}\rho\sum_j\lambda_j|\bD_{\bv}(\varphi_j/\sqrt\rho)|^2 .
 \end{split}
\end{equation}
The first equality is \eqref{covkin} with $\ba=\bv$, since $\jp=\rho\bv$
and $\sqrt\rho\,\bv=\jp/\sqrt\rho\in L^2$ by Cauchy--Schwarz. By
\eqref{orth}, the two terms in
\[
 \bD_{\bv}\varphi_j=\sqrt\rho\,\bD_{\bv}(\varphi_j/\sqrt\rho)
   -i\varphi_j\bnabla\sqrt\rho/\sqrt\rho
\]
are orthogonal with respect to the weights $\lambda_j$. Since
$\sum_j\lambda_j|\varphi_j|^2=\rho$, this gives the second equality.
It remains to show that
$|\bnu|\leq\sum_j\lambda_j|\bD_{\bv}(\varphi_j/\sqrt\rho)|^2$ pointwise.
Rotate coordinates at a given point so that $\rho\bnu$ is a direct sum
of skew-symmetric two by two blocks and zeros. By \eqref{covariant}, the
absolute value of each block entry is bounded by
$\rho\sum_j\lambda_j\big(|D_{\bv,k}(\varphi_j/\sqrt\rho)|^2
+|D_{\bv,\ell}(\varphi_j/\sqrt\rho)|^2\big)$ for the corresponding pair.
\qed

\section{Localization}\label{sec:loc}

We first recall the argument common to Theorems~\ref{main}
and~\ref{constant}. The idea is to
compare the kinetic energy near each point with the local Fermi energy.
For $c>0$ put $f=c\rho^{1/d}$, which is proportional to the local Fermi
momentum, and split each eigenfunction according to the size of $f$: for
$t>0$ let $\eta_t(\bx)=\eta(t/f(\bx))$, with $\eta_t=0$ at $f=0$, and
consider the localized density matrices
\[
 \gamma_t=\eta_t\gamma\eta_t
 =\sum_j\lambda_j|\eta_t\varphi_j\rangle\langle\eta_t\varphi_j| .
\]
If $\eta$ is supported in $[1/2,2]$, as in the proof of
Theorem~\ref{main}, then $\gamma_t$ lives where $t/2\leq f\leq 2t$.
Since $dt/t$ is invariant under dilations, \eqref{eta} gives
\begin{equation}\label{pu}
 \int_0^\infty\eta_t(\bx)^2\dt=1,\qquad
 \int_0^\infty t^2\eta_t(\bx)^2\dt=f(\bx)^2=c^2\rho(\bx)^{2/d}
\end{equation}
for every $\bx\in\Rd$ with $\rho(\bx)>0$. Thus the $\eta_t^2$ form a continuous
partition of unity, and
\[
 \sum_j\lambda_j\int_0^\infty t^2|\eta_t(\bx)\varphi_j(\bx)|^2\dt
 =c^2\rho(\bx)^{1+2/d},
\]
the Thomas--Fermi kinetic energy density up to a constant.

\begin{lemma}[Continuous IMS localization]\label{loclemma}
Let $\ba:\Rd\to\Rd$ be a measurable vector field with
$\sqrt\rho\,\ba\in L^2(\Rd;\Rd)$, so that the covariant kinetic energy $\Tr(\bD_{\ba}\gamma \bD_{\ba})$ is finite. Then
\begin{equation}\label{ims}
 \begin{split}
 &\int_0^\infty\Tr(\bD_{\ba}^2-t^2)\gamma_t\,\dt\\
 &\qquad=\Tr(\bD_{\ba}\gamma \bD_{\ba})
   +\frac{4}{d^2}\int_0^\infty\eta'(t)^2t\,dt\int_{\Rd}|\bnabla\sqrt\rho|^2
   -c^2\int_{\Rd}\rho^{1+2/d} .
 \end{split}
\end{equation}
\end{lemma}

Here $\Tr(\bD_{\ba}^2-t^2)\gamma_t$ stands for
$\Tr(\bD_{\ba}\gamma_t\bD_{\ba})-t^2\Tr\gamma_t$. Thus the left side depends on
$\gamma$ only through the localized density matrices $\gamma_t$. On the right, the price of the
localization is the gradient term. It involves neither $\ba$ nor the
phases of the eigenfunctions, so the localization is compatible with
gauge invariance. The proof of Lemma~\ref{loclemma} is given in
Appendix~\ref{app:ims}.

Theorems~\ref{main} and~\ref{constant} are both proved by bounding the
integrand on the left side in
Lemma~\ref{loclemma} from below for each $t$. Let $s_+=\max\{s,0\}$ for
$s\in\R$. If $\bD_{\ba}^2$ is self-adjoint, for example for linear $\ba$, then
\[
 \Tr(\bD_{\ba}^2-t^2)\gamma_t
 \geq-\Tr(t^2-\bD_{\ba}^2)_+\gamma_t
 \geq-\Tr\eta_t(t^2-\bD_{\ba}^2)_+\eta_t .
\]
The first inequality says that only the negative part of $\bD_{\ba}^2-t^2$
matters. It holds since $\gamma_t\geq0$ and
$\bD_{\ba}^2-t^2\geq-(t^2-\bD_{\ba}^2)_+$. The second one follows
from the Pauli principle $\gamma\leq\one$, which gives
$\gamma_t=\eta_t\gamma\eta_t\leq\eta_t^2$.

Semiclassically the trace of $(t^2-\bD_{\ba}^2)_+$ per unit volume at
$\bx\in\Rd$ is
\[
 (2\pi)^{-d}\int_{\Rd}\big(t^2-|\bp-\ba(\bx)|^2\big)_+\,d\bp
 =(2\pi)^{-d}\int_{\Rd}\big(t^2-|\bp|^2\big)_+\,d\bp=L_dt^{d+2},
\]
where
\[
 L_d=(2\pi)^{-d}\int_{|\bp|\leq1}(1-|\bp|^2)\,d\bp .
\]
The vector potential drops out by a translation in $\bp$. This suggests the lower bound $-L_dt^{d+2}\int_{\Rd}\eta_t^2$. It is valid
for linear $\ba$ by Lemma~\ref{landaulemma} in Appendix~\ref{app:landau},
and in the proof of Theorem~\ref{main} it holds up to errors that we
control. As in \eqref{pu}, integration in $t$ with the substitution
$s=t/f(\bx)$ gives
\[
 -L_d\int_0^\infty t^{d+2}\int_{\Rd}\eta_t^2\,\dt
 =-\kappa L_dc^{d+2}\int_{\Rd}\rho^{1+2/d},\qquad
 \kappa=\int_0^\infty\eta(t)^2t^{d+1}dt .
\]
Then Lemma~\ref{loclemma} bounds
$\Tr(\bD_{\ba}\gamma \bD_{\ba})$ from below by
$(c^2-\kappa L_dc^{d+2})\int_{\Rd}\rho^{1+2/d}$ minus the gradient term, and it
remains to choose $c$. For every $\kappa>0$,
\begin{equation}\label{opt}
 \max_{c>0}\big(c^2-\kappa L_d c^{d+2}\big)=\TF\kappa^{-2/d}.
\end{equation}
The maximum is attained at $c^d=2/((d+2)\kappa L_d)$. The value follows
from $L_d=2(2\pi)^{-d}|B_1|/(d+2)$, where $|B_1|=\pi^{d/2}/\Gamma(1+d/2)$
is the volume of the unit ball.

\section{\texorpdfstring{Proof of Theorem~\ref{main}}{Proof of Theorem 2}}\label{sec:main}

We use Lemma~\ref{loclemma} with $\ba=\bv$.

\medskip\noindent\textbf{Step 1. Smoothness and notation.}
Assume first that $\gamma$ has finite rank, that its eigenfunctions are
smooth and coincide outside a compact set with multiples of a fixed
real Gaussian, and that $\rho>0$ everywhere. Then $\bv$ is smooth and compactly
supported. Take $\eta$ smooth, supported in $[1/2,2]$ and satisfying \eqref{eta},
and fix $c$ as in \eqref{opt} for $\kappa=1$. Constants in $\lesssim$
and $\asymp$ depend only on $d$ and fixed cutoffs.

\medskip\noindent\textbf{Step 2. Decomposition in momentum space.}
For a smooth function $g:\Rd\to\mathbb C$ of at most polynomial growth let
\[
 k_g(\bx)=(2\pi)^{-d}\int_{\Rd} e^{i\bp\cdot\bx}g(\bp)\,d\bp ,
\]
understood in the sense of tempered distributions if $g$ is not integrable.
For a vector field $\mathbf g:\Rd\to\mathbb C^d$ with such components the
integral is taken componentwise, and we write $\bk_{\mathbf g}$.

The following theorem collects the properties of the decomposition that we
need. It is proved in Appendix~\ref{app:momentum}.

\begin{theorem}[Momentum decomposition]\label{momentum}
Let $d\geq2$. There is a smooth real vector field $\bq=(q_1,\dots,q_d)$ on
$\Rd$, equal to $\bp$ times a radial function, such that for every dyadic
$0<\delta\leq1/8$ there are real functions
$g_1,\dots,g_M\in C_c^\infty(\Rd)$ and signs $\sigma_i=\pm1$, with $M$
depending on $\delta$, for which
\begin{equation}\label{split}
 \boxed{
 |\bp|^2-1=|\bp+\bq(\bp)|^2+\sum_{i=1}^M\sigma_i g_i(\bp)^2
 }
\end{equation}
and
\begin{equation}\label{volume}
 (2\pi)^{-d}\sum_{\substack{1\leq i\leq M\\ \sigma_i=-1}}\int_{\Rd} g_i^2\leq L_d+C\delta^2 .
\end{equation}
Moreover, the kernels have the following properties.
\begin{enumerate}
\item[\textup{(i)}] $\bk_{\bq}$ is an integrable function, continuous on
$\Rd\setminus\{0\}$, with $\bk_{\bq}(\bx)\parallel\bx$ for all $\bx\neq0$.
For all $\bx\neq0$ and $N\geq0$,
\begin{equation}\label{tail}
 |\bk_{\bq}(\bx)|\leq C_N|\bx|^{1-d}(1+|\bx|)^{-N}.
\end{equation}
\item[\textup{(ii)}] For each $g_i$ there are a dyadic scale
$\delta\leq\ell\leq1$ and a unit vector $\be$ such that for all
$\ba\in\Rd$ and $N\geq0$,
\begin{equation}\label{cap}
 |k_{g_i}(\ba)|\leq C_N\sqrt\ell\,\det\bS\,(1+|\bS\ba|)^{-N},
 \quad \bS=\ell\,\be\otimes\be+\sqrt\ell\,(\one-\be\otimes\be).
\end{equation}
At most $C\ell^{-(d-1)/2}$ of the $g_i$ have the same scale $\ell$.
\end{enumerate}
The constants $C$ and $C_N$ depend only on $d$ and $N$.
\end{theorem}

Here $\bk_{\bq}(\bx)\parallel\bx$ means that the vector
$\bk_{\bq}(\bx)\in\mathbb C^d$ is a complex multiple of $\bx$, possibly
zero. Equivalently, $\bw\cdot \bk_{\bq}(\bx)=0$ for every $\bw\in\Rd$ with
$\bw\cdot\bx=0$, which is the form used in Step~3.

The square $|\bp+\bq(\bp)|^2$ carries the high momenta and is retained in Step~4.
Each $g_i$ of scale $\ell<1$ is supported in a cap near the unit sphere with
center $\be$, thickness of order $\ell$ and diameter of order $\sqrt\ell$, see
Figure~\ref{fig:split}. In Steps~3 to~5 we fix a dyadic $0<\delta\leq1/8$ and the
corresponding $g_i$ and $\sigma_i$. We choose $\delta$ in Step~6.

\medskip\noindent\textbf{Step 3. Quantization with a phase.}
Put
\[
 \Phi(\bx,\by)=\int_{[\by,\bx]}\bv\cdot d\bz .
\]
For $t>0$ and $g$ as in Step~2 let $Q_t(g)$ be the operator with the kernel
\[
 \boxed{Q_t(g)(\bx,\by)=e^{i\Phi(\bx,\by)}t^d k_g(t(\bx-\by)).}
\]
In other words, $Q_t(g)$ is the magnetic Weyl quantization \cite{MP} of the
symbol $\bp\mapsto g(\bp/t)$ with vector potential $\bv$. For a vector field
the components are taken separately, as for $\bk_{\bq}$.

\begin{lemma}\label{quantization}
Let $t>0$. If $g$ is real, then the kernel of $Q_t(g)$ is Hermitian. In the
sense of distributions,
\[
 tQ_t(\bp)=\bD_{\bv},\qquad t^2Q_t(|\bp|^2)=\bD_{\bv}^2 ,
\]
and the field $\bq$ of Theorem~\ref{momentum} satisfies
\begin{equation}\label{cancel}
 \sum_{k=1}^d D_{\bv,k}\, Q_t(q_k)=tQ_t(\bp\cdot\bq(\bp))
 =\sum_{k=1}^d Q_t(q_k)\,D_{\bv,k} .
\end{equation}
\end{lemma}

\begin{proof}
If $g$ is real, then $k_g(-\bx)=\overline{k_g(\bx)}$. Since
$\Phi(\by,\bx)=-\Phi(\bx,\by)$, the kernel of $Q_t(g)$ is Hermitian.

Let $\psi\in C_c^\infty(\Rd)$. The distributions
$t^dk_{\bp}(t(\bx-\by))$ and $t^dk_{|\bp|^2}(t(\bx-\by))$ are the kernels of
$-i\bnabla/t$ and $-\bDelta/t^2$. For
fixed $\bx$ we apply these operators to
$\by\mapsto e^{i\Phi(\bx,\by)}\psi(\by)$ and obtain
\begin{align}
 (tQ_t(\bp)\psi)(\bx)
 &=-i\bnabla_{\by}\big(e^{i\Phi(\bx,\by)}\psi(\by)\big)\big|_{\by=\bx},
 \label{quantp}\\
 (t^2Q_t(|\bp|^2)\psi)(\bx)
 &=-\bDelta_{\by}\big(e^{i\Phi(\bx,\by)}\psi(\by)\big)\big|_{\by=\bx}.
 \label{quantpp}
\end{align}
Since $\bv$ is smooth, Taylor expansion of
$\Phi(\bx,\bx+\ba)=-\int_0^1\bv(\bx+s\ba)\cdot\ba\,ds$ in $\ba$ gives
\[
 \Phi(\bx,\bx+\ba)=-\bv(\bx)\cdot\ba
 -\frac12\sum_{k,\ell=1}^d\partial_kv_\ell(\bx)\,a_ka_\ell+O(|\ba|^3) .
\]
Reading off the coefficients, we obtain
\[
 \Phi(\bx,\bx)=0,\qquad
 \bnabla_{\by}\Phi(\bx,\by)\big|_{\by=\bx}=-\bv(\bx),\qquad
 \bDelta_{\by}\Phi(\bx,\by)\big|_{\by=\bx}=-(\bnabla\cdot\bv)(\bx).
\]
The right side of \eqref{quantp} is therefore
$(-i\bnabla\psi-\bv\psi)(\bx)=(\bD_{\bv}\psi)(\bx)$, and that of
\eqref{quantpp} is
\[
 \big(-\bDelta\psi+2i\,\bv\cdot\bnabla\psi+i(\bnabla\cdot\bv)\psi
 +|\bv|^2\psi\big)(\bx)=(\bD_{\bv}^2\psi)(\bx) .
\]

For the first equality in \eqref{cancel}, note that
$D_{\bv,k}=-i\partial_{x_k}-v_k(\bx)$ acts on the kernel of $Q_t(q_k)$ in the
variable $\bx$. The product rule holds in the sense of distributions, since
$e^{i\Phi}$ is smooth, and
$-i\partial_{x_k}e^{i\Phi(\bx,\by)}=e^{i\Phi(\bx,\by)}\,\partial_{x_k}\Phi(\bx,\by)$.
Thus the kernel of $D_{\bv,k}Q_t(q_k)$ is
\[
 \begin{split}
 &\big(-i\partial_{x_k}-v_k(\bx)\big)
  \Big[e^{i\Phi(\bx,\by)}t^dk_{q_k}(t(\bx-\by))\Big]\\
 &\quad=e^{i\Phi(\bx,\by)}t^d\Big(-i\partial_{x_k}\big[k_{q_k}(t(\bx-\by))\big]
  +\big(\partial_{x_k}\Phi(\bx,\by)-v_k(\bx)\big)k_{q_k}(t(\bx-\by))\Big).
 \end{split}
\]
Summing over $k$, we see that $\sum_{k=1}^d D_{\bv,k}Q_t(q_k)$ has the kernel
\begin{equation}\label{sumkernel}
 e^{i\Phi(\bx,\by)}t^d\Big(-i\bnabla_{\bx}\cdot\big[\bk_{\bq}(t(\bx-\by))\big]
 +\big(\bnabla_{\bx}\Phi(\bx,\by)-\bv(\bx)\big)\cdot
 \bk_{\bq}(t(\bx-\by))\Big).
\end{equation}
Since $-i\partial_ke^{i\bp\cdot\bx}=p_ke^{i\bp\cdot\bx}$, we have
$-i\bnabla\cdot\bk_{\bq}=k_{\bp\cdot\bq(\bp)}$ and hence
\[
 -i\bnabla_{\bx}\cdot\big[\bk_{\bq}(t(\bx-\by))\big]
 =t\,k_{\bp\cdot\bq(\bp)}(t(\bx-\by)) .
\]
Therefore the first term in \eqref{sumkernel} is the kernel of
$tQ_t(\bp\cdot\bq(\bp))$. The second term in \eqref{sumkernel} is a locally
integrable function by
Theorem~\ref{momentum}\textup{(i)}, and it suffices to show that it vanishes
for $\bx\neq\by$. For $s>0$ we have
\[
 \Phi(\by+s(\bx-\by),\by)=\int_0^s\bv(\by+r(\bx-\by))\cdot(\bx-\by)\,dr .
\]
Differentiation at $s=1$ gives
$(\bnabla_{\bx}\Phi(\bx,\by)-\bv(\bx))\cdot(\bx-\by)=0$. Since
$\bk_{\bq}(t(\bx-\by))\parallel\bx-\by$, the second term in
\eqref{sumkernel} vanishes for $\bx\neq\by$. This proves the first equality in
\eqref{cancel}.
As $\bp\cdot\bq(\bp)$ and the $q_k$ are real, taking adjoints gives the second
equality in \eqref{cancel}.
\end{proof}

\medskip\noindent\textbf{Step 4. Lower bound.}
For $\bx\in\Rd$ define $\Sigma(\bx)\geq0$ by
\[
 \begin{split}
 \Sigma(\bx)^2&=\int_0^\infty\big[(\bD_{\bv}+tQ_t(\bq))
   \,\gamma_t\,(\bD_{\bv}+tQ_t(\bq))\big](\bx,\bx)\dt\\
 &=\int_0^\infty\sum_j\lambda_j
       \abs{\big[(\bD_{\bv}+t Q_t(\bq))(\eta_t\varphi_j)\big](\bx)}^2\dt .
 \end{split}
\]
In the first line the product is summed over the $d$ components, as in
$\Tr(\bD_{\bv}\gamma_t\bD_{\bv})$, and we take the diagonal of its integral kernel,
which is continuous under the assumptions of Step~1. The second line follows from
$\gamma_t=\sum_j\lambda_j|\eta_t\varphi_j\rangle\langle\eta_t\varphi_j|$, since
the components of $\bD_{\bv}+tQ_t(\bq)$ are symmetric by Lemma~\ref{quantization}.

Let $g$ be one of the functions $g_1,\dots,g_M$ of Theorem~\ref{momentum} or one
of the components $q_1,\dots,q_d$ of $\bq$, and put
\begin{equation}\label{error}
 \begin{split}
 \mathcal E_g=\int_0^\infty\dt\, t^{2d+2}
 \iiint_{\R^{3d}}&|\gamma_t(\bx,\by)|\,|k_g(t(\bx-\bz))\,k_g(t(\bz-\by))|\\
 &\times h(\tri)\,d\bx\,d\by\,d\bz ,
 \end{split}
\end{equation}
where $\tri$ is the triangle with vertices $\bx,\bz,\by$ and
\[
 h(\tri)=\abs{1-\exp\Big(i\oint_{\partial\tri}\bv\cdot d\bw\Big)} .
\]
This does not depend on the orientation of $\partial\tri$. The error term
is
\[
 \mathcal E=\sum_{i=1}^M\mathcal E_{g_i}+\sum_{k=1}^d\mathcal E_{q_k} .
\]

\begin{lemma}\label{lowerlemma}
Under the assumptions of Step~1, $\Sigma$ belongs to $L^2(\Rd)$ and
\begin{equation}\label{lower}
 \boxed{
 \int_0^\infty\Tr(\bD_{\bv}^2-t^2)\gamma_t\,\dt
 \geq\|\Sigma\|_2^2-(L_d+C\delta^2)c^{d+2}\kappa\int_{\Rd}\rho^{1+2/d}-\mathcal E ,
 }
\end{equation}
where $\kappa=\int_0^\infty\eta(t)^2t^{d+1}dt$ and $C$ is the constant of
Theorem~\ref{momentum}.
\end{lemma}

\begin{proof}
By the assumptions of Step~1, $\eta_t$ is smooth, and it has compact support
since $\rho$ tends to zero at infinity. Hence
$\eta_t\varphi_j\in C_c^\infty(\Rd)$, and we may apply the identities of
Lemma~\ref{quantization} to these functions.

Since $|Q_t(\bq)(\bx,\by)|=t^d|\bk_{\bq}(t(\bx-\by))|$, Young's inequality
gives $\|Q_t(\bq)\psi\|_2\leq\|\bk_{\bq}\|_1\|\psi\|_2$. Therefore
\[
 \|\Sigma\|_2^2\leq2\int_0^\infty\big(\Tr(\bD_{\bv}\gamma_t\bD_{\bv})
 +\|\bk_{\bq}\|_1^2\,t^2\Tr\gamma_t\big)\dt ,
\]
which is finite by Lemma~\ref{loclemma} and \eqref{pu}.

To prove \eqref{lower} we may assume that $\mathcal E<\infty$. For real $g$
put
\[
 \mathcal R_t(g)=Q_t(g^2)-Q_t(g)^2 .
\]
We first show that
\begin{equation}\label{phaseerror}
 \int_0^\infty t^2\,|\Tr\mathcal R_t(g)\gamma_t|\dt\leq\mathcal E_g
\end{equation}
if $g$ is one of the $g_i$ or $q_k$. Since $k_{g^2}$ is the convolution of
$k_g$ with itself, the kernels of $Q_t(g^2)$ and $Q_t(g)^2$ differ only in the
phase, and
\[
 \begin{split}
 \mathcal R_t(g)(\bx,\by)=t^{2d}\int_{\Rd}
  &\big(e^{i\Phi(\bx,\by)}-e^{i\Phi(\bx,\bz)+i\Phi(\bz,\by)}\big)\\
  &\times k_g(t(\bx-\bz))\,k_g(t(\bz-\by))\,d\bz .
 \end{split}
\]
By the definition of $\Phi$,
\[
 \Phi(\bx,\bz)+\Phi(\bz,\by)-\Phi(\bx,\by)
 =\oint_{\partial\tri}\bv\cdot d\bw ,
\]
where $\partial\tri$ is traversed from $\by$ to $\bz$ to $\bx$ and back to
$\by$. Hence
\[
 \begin{split}
 \big|e^{i\Phi(\bx,\by)}-e^{i\Phi(\bx,\bz)+i\Phi(\bz,\by)}\big|
 &=\big|1-e^{i(\Phi(\bx,\bz)+\Phi(\bz,\by)-\Phi(\bx,\by))}\big|\\
 &=\abs{1-\exp\Big(i\oint_{\partial\tri}\bv\cdot d\bw\Big)}
 =h(\tri) .
 \end{split}
\]
We multiply
the kernel of $\mathcal R_t(g)$ by $\gamma_t(\by,\bx)$, whose modulus is
$|\gamma_t(\bx,\by)|$, and integrate. This gives \eqref{phaseerror}.

Next we apply $t^2Q_t$ to the decomposition of $|\bp|^2-1$ in
Theorem~\ref{momentum}. We have $Q_t(1)=\one$ and
\[
 |\bp+\bq(\bp)|^2=|\bp|^2+2\bp\cdot\bq(\bp)+|\bq(\bp)|^2 .
\]
By Lemma~\ref{quantization},
\[
 t^2Q_t(|\bp+\bq(\bp)|^2)=\bD_{\bv}^2
 +t\sum_{k=1}^d\big(D_{\bv,k}Q_t(q_k)+Q_t(q_k)D_{\bv,k}\big)
 +t^2\sum_{k=1}^dQ_t(q_k^2) .
\]
Writing $Q_t(q_k^2)=Q_t(q_k)^2+\mathcal R_t(q_k)$ and
$Q_t(g_i^2)=Q_t(g_i)^2+\mathcal R_t(g_i)$ and completing the squares, we obtain
\begin{equation}\label{opid}
 \begin{split}
 \bD_{\bv}^2-t^2={}&\sum_{k=1}^d\big(D_{\bv,k}+tQ_t(q_k)\big)^2
  +t^2\sum_{i=1}^M\sigma_iQ_t(g_i)^2\\
 &+t^2\sum_{k=1}^d\mathcal R_t(q_k)+t^2\sum_{i=1}^M\sigma_i\mathcal R_t(g_i) .
 \end{split}
\end{equation}
We take the expectation of \eqref{opid} in $\eta_t\varphi_j$, multiply by
$\lambda_j$ and sum over $j$. The operators $D_{\bv,k}+tQ_t(q_k)$ and
$Q_t(g_i)$ are symmetric by Lemma~\ref{quantization}, so their squares give
squares of norms. We discard those with $\sigma_i=1$ and find
\begin{equation}\label{fixedt}
 \begin{split}
 \Tr(\bD_{\bv}^2-t^2)\gamma_t
 \geq{}&\sum_j\lambda_j\|(\bD_{\bv}+tQ_t(\bq))(\eta_t\varphi_j)\|_2^2\\
 &-t^2\sum_{\substack{1\leq i\leq M\\ \sigma_i=-1}}
   \sum_j\lambda_j\|Q_t(g_i)(\eta_t\varphi_j)\|_2^2\\
 &-t^2\sum_{k=1}^d|\Tr\mathcal R_t(q_k)\gamma_t|
  -t^2\sum_{i=1}^M|\Tr\mathcal R_t(g_i)\gamma_t| .
 \end{split}
\end{equation}
Let $\|\cdot\|_{\mathfrak S_2}$ denote the Hilbert--Schmidt norm. Since
$\gamma\leq\one$, Plancherel's theorem gives
\[
 \sum_j\lambda_j\|Q_t(g_i)(\eta_t\varphi_j)\|_2^2
 \leq\|Q_t(g_i)\eta_t\|_{\mathfrak S_2}^2
 =\frac{t^d}{(2\pi)^d}\int_{\Rd} g_i^2\int_{\Rd}\eta_t^2 .
\]
By the bound on the integrals of the $g_i^2$ in Theorem~\ref{momentum}, the
second line of \eqref{fixedt} is therefore at least
$-(L_d+C\delta^2)\,t^{d+2}\int_{\Rd}\eta_t^2$.

Finally, we integrate \eqref{fixedt} with respect to $dt/t$. The first line
gives $\|\Sigma\|_2^2$. For the second line, the substitution $s=t/f(\bx)$ gives the pointwise identity
\[
 \int_0^\infty t^{d+2}\eta_t(\bx)^2\,\dt=\kappa f(\bx)^{d+2}
 =\kappa c^{d+2}\rho(\bx)^{1+2/d} .
\]
The third line is at least $-\mathcal E$ by \eqref{phaseerror}.
This proves \eqref{lower}.
\end{proof}

\medskip\noindent\textbf{Step 5. Bound on the error term.}
It remains to bound the error term $\mathcal E$ in Lemma~\ref{lowerlemma}. For
this we use Lemma~\ref{triangle} in Appendix~\ref{app:triangle}, which bounds
$h(\tri)$ in terms of $\rho$, $\bnu$ and $\Sigma$.

\begin{lemma}\label{phaselemma}
Under the assumptions of Step~1,
\begin{equation}\label{bound}
 \mathcal E\lesssim\delta^{-(d+1)/2}\int_{\Rd}|\bnabla\sqrt\rho|^2
 +\delta^{-(d-1)/2}\bigg(\int_{\Rd}\rho|\bnu|
  +\Big(\int_{\Rd}|\bnabla\sqrt\rho|^2\Big)^{1/2}\|\Sigma\|_2\bigg),
\end{equation}
where the implied constant depends only on $d$ and, in particular, not on
$\eta$.
\end{lemma}

\begin{proof}
\emph{Outline.}
Let $g$ be one of the functions $g_1,\dots,g_M,q_1,\dots,q_d$. For $g=g_i$ let
$\ell$, $\be$ and $\bS$ be as in Theorem~\ref{momentum}\textup{(ii)}. For
$g=q_k$ put $\ell=1$ and $\bS=\one$. The main task is to show that
\begin{equation}\label{sumT}
 \mathcal E_g\lesssim\ell^{-1}\int_{\Rd}|\bnabla\sqrt\rho|^2
 +\int_{\Rd}\rho|\bnu|
 +\Big(\int_{\Rd}|\bnabla\sqrt\rho|^2\Big)^{1/2}\|\Sigma\|_2 .
\end{equation}
We split the $t$ integral in the definition \eqref{error} of $\mathcal E_g$ into the
intervals $2^n\leq t<2^{n+1}$, $n\in\mathbb Z$. Thus
$\mathcal E_g=\sum_{n\in\mathbb Z}\mathcal E_{g,n}$ with
\[
 \mathcal E_{g,n}=
 \int_{2^n}^{2^{n+1}}\!\dt\,t^{2d+2}\!\iiint_{\R^{3d}}|\gamma_t(\bx,\by)|\,
 |k_g(t(\bx-\bz))\,k_g(t(\bz-\by))|\,h(\tri)\,d\bx\,d\by\,d\bz .
\]
For fixed $n$ set
\[
 R_n=\Big(\frac{2^{n-1}}c\Big)^{d/2} .
\]
This is the order of $\sqrt\rho$ at the points $\bx$ and $\by$ that
contribute to $\mathcal E_{g,n}$. We show that
\begin{equation}\label{perT}
 \begin{split}
 \mathcal E_{g,n}\lesssim{}&
  \ell^{-1}\int_{\{R_n/4\leq\sqrt\rho\leq R_n\}}|\bnabla\sqrt\rho|^2
  +R_n^2\int_{\{\sqrt\rho\geq R_n/4\}}|\bnu|\\
 &+\int_{\{R_n/4\leq\sqrt\rho\leq R_n\}}|\bnabla\sqrt\rho|\,\Sigma .
 \end{split}
\end{equation}

The proof of \eqref{perT} consists of parts (a) to (d). In (a) we bound the
integral of $|\gamma_t(\bx,\by)|$ over $2^n\leq t<2^{n+1}$ by a kernel
$R_n^2F_n(\bx,\by)$ that does not depend on $t$. In (b) we use this and the decay
of $k_g$ to bound $\mathcal E_{g,n}$ by an average of $R_n^2h(\tri)$ over
triangles $\tri$ of controlled size. In (c) we
show that the same average of $\int_{\tri}K$ is at most a constant times
$\int_{\Rd}K$ for every function $K\geq0$. In (d) we bound $R_n^2h(\tri)$ by
Lemma~\ref{triangle} and estimate the average of each of the resulting terms
with the help of (c). Then we sum \eqref{perT} over $n$ in (e), which gives
\eqref{sumT}, and \eqref{sumT} over $g$ in (f), which gives \eqref{bound}.

\medskip
\emph{\textup{(a)} Bounds on the kernel of $\gamma_t$.}
Let $E_n=\{2^{n-1}\leq f\leq2^{n+2}\}$ and
\[
 F_n(\bx,\by)=R_n^{-2}\,\one_{E_n}(\bx)\,|\gamma(\bx,\by)|\,\one_{E_n}(\by) .
\]
Let $2^n\leq t<2^{n+1}$. As $\eta$ is supported in $[1/2,2]$, the kernel
\[
 \gamma_t(\bx,\by)=\eta_t(\bx)\gamma(\bx,\by)\eta_t(\by)
\]
vanishes unless $\bx,\by\in E_n$. Since
$\int_0^\infty|\eta_t(\bx)\eta_t(\by)|\,dt/t\leq1$ by the Cauchy--Schwarz
inequality and \eqref{pu}, we obtain
\begin{equation}\label{gammaF}
 \int_{2^n}^{2^{n+1}}|\gamma_t(\bx,\by)|\dt
 =|\gamma(\bx,\by)|\int_{2^n}^{2^{n+1}}|\eta_t(\bx)\eta_t(\by)|\dt
 \leq R_n^2F_n(\bx,\by) .
\end{equation}
Moreover,
\begin{equation}\label{pauli}
 F_n(\bx,\by)\lesssim1\quad(\bx,\by\in\Rd),\qquad
 \sup_{\bx\in\Rd}\int_{\Rd} F_n(\bx,\by)^{d+1}d\by\lesssim2^{-dn}.
\end{equation}
Indeed, $\sqrt\rho=(f/c)^{d/2}$ gives
\begin{equation}\label{sizerho}
 R_n\leq\sqrt\rho\leq8^{d/2}R_n\quad\text{on }E_n ,
\end{equation}
and $|\gamma(\bx,\by)|^2\leq\rho(\bx)\rho(\by)$. This proves the first bound. By
$\gamma^2\leq\gamma$ we have
$\int_{\Rd}|\gamma(\bx,\by)|^2d\by\leq\rho(\bx)$, so for $\bx\in E_n$,
\[
 \int_{\Rd}F_n(\bx,\by)^{d+1}d\by\lesssim\int_{\Rd}F_n(\bx,\by)^2d\by
 \leq R_n^{-4}\rho(\bx)\lesssim R_n^{-2}\lesssim2^{-dn} .
\]

\medskip
\emph{\textup{(b)} Reduction to an average over triangles.}
We measure the sides of $\tri$ in units adapted to the decay of $k_g$.
Put $\bB=2^{-n}\bS^{-1}$ and, for fixed $\bx$, substitute
\[
 \bz=\bx+\ba,\quad \by=\bz+\bb,\qquad \ba=\bB\bu,\quad \bb=\bB\bu',
\]
so that
\[
 d\bz\,d\by=(\det\bB)^2d\bu\,d\bu'=2^{-2dn}(\det\bS)^{-2}d\bu\,d\bu' .
\]
Let $N=2d+4$ and
\[
 W(\bu,\bu')=
 \begin{cases}
  (1+|\bu|+|\bu'|)^{-N}, & g=g_i,\\
  |\bu|^{1-d}|\bu'|^{1-d}(1+|\bu|)^{-N}(1+|\bu'|)^{-N}, & g=q_k .
 \end{cases}
\]
Then for all $t\geq2^n$,
\begin{equation}\label{kernelW}
 |k_g(t(\bx-\bz))\,k_g(t(\bz-\by))|\lesssim\ell\,(\det\bS)^2\,W(\bu,\bu') .
\end{equation}
To see this, note that
\[
 |\bS\,t(\bx-\bz)|=\frac t{2^n}|\bu|\geq|\bu|,\qquad
 |\bS\,t(\bz-\by)|=\frac t{2^n}|\bu'|\geq|\bu'| .
\]
For $g=g_i$ the bound follows from Theorem~\ref{momentum}\textup{(ii)} and
$1+|\bu|+|\bu'|\leq(1+|\bu|)(1+|\bu'|)$. For $g=q_k$ it follows from
Theorem~\ref{momentum}\textup{(i)}, since $|k_{q_k}|\leq|\bk_{\bq}|$ and the
bound on $|\bk_{\bq}(\bx)|$ is decreasing in $|\bx|$.

The right side of \eqref{kernelW} does not depend on $t$, and neither does
$\tri$, whose vertices are now $\bx$, $\bz=\bx+\bB\bu$ and
$\by=\bx+\bB(\bu+\bu')$. Hence $t$ enters only through
$t^{2d+2}|\gamma_t(\bx,\by)|$, and by \eqref{gammaF},
\[
 \int_{2^n}^{2^{n+1}}t^{2d+2}|\gamma_t(\bx,\by)|\dt\leq2^{(n+1)(2d+2)}R_n^2F_n(\bx,\by) .
\]
The powers of $\det\bS$ cancel and $2^{n(2d+2)}2^{-2dn}=2^{2n}$. Thus
\begin{equation}\label{avg}
 \mathcal E_{g,n}\lesssim\ell\,2^{2n}\int_{\R^{2d}}d\bu\,d\bu'\,W(\bu,\bu')
 \int_{\Rd} d\bx\, F_n(\bx,\by)\,R_n^2h(\tri) .
\end{equation}

We need two facts about this average. First, the weight satisfies
\begin{equation}\label{weight}
 \int_{\R^{2d}}(1+|\bu|+|\bu'|)^3\,W(\bu,\bu')\,d\bu\,d\bu'\lesssim1 .
\end{equation}
For $g=g_i$ this holds since $N-3>2d$. For $g=q_k$ the left side is at most
\[
 \Big(\int_{\Rd}|\bu|^{1-d}(1+|\bu|)^{3-N}d\bu\Big)^2 ,
\]
and in polar coordinates the integral is a constant times
$\int_0^\infty(1+r)^{3-N}dr$, which is finite since $N>4$.

Second, the perimeter $\perim$ and the area $|\tri|$ satisfy
\begin{equation}\label{sizes}
 \perim\leq2^{1-n}\ell^{-1}(|\bu|+|\bu'|),\qquad
 |\tri|\leq\tfrac12\,2^{-2n}\ell^{-3/2}|\bu|\,|\bu'| .
\end{equation}
Indeed, the sides of $\tri$ are $\ba$, $\bb$ and $\ba+\bb$, so
$\perim\leq2(|\ba|+|\bb|)$ and $|\tri|=\frac12|\ba\wedge\bb|$. For $g=q_k$ we
have $\bB=2^{-n}\one$ and $\ell=1$, and \eqref{sizes} follows. For $g=g_i$ the
matrix $\bB$ has the eigenvalue $2^{-n}\ell^{-1}$ in the direction $\be$ and
the eigenvalue $2^{-n}\ell^{-1/2}$ on the orthogonal complement of $\be$. As
$\ell\leq1$, the first one is the norm of $\bB$. The map
$\bu\wedge\bu'\mapsto\bB\bu\wedge\bB\bu'$ has norm equal to the product of the
two largest eigenvalues of $\bB$, which is $2^{-2n}\ell^{-3/2}$.

\medskip
\emph{\textup{(c)} Averages of integrals over $\tri$.}
The points of $\tri$ are $\bw=\bx+\alpha\ba+\beta\bb$ with
$0\leq\beta\leq\alpha\leq1$. We first fix $\alpha$ and $\beta$.

\begin{claim}
Let $0\leq\beta<\alpha\leq1$ and $0\leq m\leq3$. Then for
every measurable function $K:\Rd\to[0,\infty)$,
\[
 \int_{\R^{2d}}d\bu\,d\bu'\,(1+|\bu|+|\bu'|)^m\,W(\bu,\bu')
 \int_{\Rd} d\bx\,F_n(\bx,\by)K(\bw)
 \lesssim\frac{\sqrt\ell}{(\alpha-\beta)^{d/(d+1)}}\int_{\Rd} K .
\]
\end{claim}

\begin{proof}[Proof of the claim]
Let first $g=q_k$. By \eqref{pauli}, $F_n\lesssim1$, and for fixed $\bu,\bu'$ the
point $\bw$ is a translate of $\bx$. Hence the integral over $\bx$ is at most
$C\int_{\Rd}K$, and the claim follows from \eqref{weight}, since $\ell=1$ and
$\alpha-\beta\leq1$.

Now let $g=g_i$ and $\theta=\alpha-\beta$. We translate $\bx$ so that $\bw$
becomes the integration variable, and fix $\bw$. Then
\[
 \bx=\bw-\bB(\alpha\bu+\beta\bu'),\qquad
 \by=\bw+\bB\big((1-\alpha)\bu+(1-\beta)\bu'\big),
\]
and it suffices to show that
\[
 \int_{\R^{2d}}F_n(\bx,\by)\,\frac{d\bu\,d\bu'}{(1+|\bu|+|\bu'|)^{N-m}}
 \lesssim\sqrt\ell\,\theta^{-d/(d+1)} .
\]
The Jacobian of $(\bu,\bu')\mapsto(\bx,\by)$ is $\theta^d(\det\bB)^2$, since
$|{-\alpha(1-\beta)}+\beta(1-\alpha)|=\theta$. Moreover,
$|\bB^{-1}(\bx-\bw)|=|\alpha\bu+\beta\bu'|\leq|\bu|+|\bu'|$. Thus \eqref{pauli} gives
\[
 \begin{split}
 &\int_{\R^{2d}}F_n(\bx,\by)^{d+1}\,\frac{d\bu\,d\bu'}{(1+|\bu|+|\bu'|)^{N-m}}\\
 &\qquad\leq\frac1{\theta^d(\det\bB)^2}\int_{\Rd}
  \frac{d\bx}{(1+|\bB^{-1}(\bx-\bw)|)^{N-m}}\int_{\Rd}F_n(\bx,\by)^{d+1}d\by\\
 &\qquad\lesssim\frac{2^{-dn}}{\theta^d\det\bB}=\theta^{-d}\det\bS
 =\theta^{-d}\ell^{(d+1)/2} .
 \end{split}
\]
Since $N-m>2d$, the weight $(1+|\bu|+|\bu'|)^{m-N}$ is integrable over
$\R^{2d}$, and H\"older's inequality with respect to this weight
with exponents $d+1$ and $(d+1)/d$ proves the claim.
\end{proof}

Now we integrate over $\tri$. In the parametrization
$\bw=\bx+\alpha\ba+\beta\bb$ we have
$d\bw=|\ba\wedge\bb|\,d\alpha\,d\beta=2|\tri|\,d\alpha\,d\beta$, so that
\begin{equation}\label{param}
 \int_{\tri} K(\bw)\,d\bw
 =2|\tri|\int_{0\leq\beta<\alpha\leq1}K(\bx+\alpha\ba+\beta\bb)
 \,d\alpha\,d\beta .
\end{equation}
By \eqref{sizes}, $|\tri|\leq2^{-2n}\ell^{-3/2}(1+|\bu|+|\bu'|)^2$. Hence the
claim with $m=2$ gives
\begin{equation}\label{area}
 \begin{split}
 &\ell\,2^{2n}\int_{\R^{2d}}d\bu\,d\bu'\,W(\bu,\bu')
 \int_{\Rd} d\bx\, F_n(\bx,\by)\int_{\tri}K(\bw)\,d\bw\\
 &\qquad\lesssim\int_{0\leq\beta<\alpha\leq1}
 \frac{d\alpha\,d\beta}{(\alpha-\beta)^{d/(d+1)}}\int_{\Rd}K
 \lesssim\int_{\Rd}K ,
 \end{split}
\end{equation}
since the integral over $\alpha,\beta$ is at most
$\int_0^1\theta^{-d/(d+1)}d\theta=d+1$.

\medskip
\emph{\textup{(d)} Application of Lemma~\ref{triangle}.}
If $F_n(\bx,\by)\neq0$, then $\bx\in E_n$, and \eqref{sizerho} gives
$\sqrt{\rho(\bx)}\geq R_n$. Hence we may apply Lemma~\ref{triangle} with
$R=R_n$ and obtain
\[
 \begin{split}
 R_n^2h(\tri)\lesssim{}&\perim\int_{\partial\tri}
  \one_{\{R_n/2\leq\sqrt\rho\leq R_n\}}|\bnabla\sqrt\rho|^2\\
 &+\int_{\tri}\big(R_n^2\one_{\{\sqrt\rho\geq R_n/4\}}|\bnu|
  +\one_{\{R_n/4\leq\sqrt\rho\leq R_n/2\}}|\bnabla\sqrt\rho|\,\Sigma\big)\\
 &+\int_{\tri}\one_{\{R_n/4\leq\sqrt\rho\leq R_n/2\}}
  |\bnabla\sqrt\rho|\,f\sqrt\rho .
 \end{split}
\]
We insert this into \eqref{avg} and bound the contributions of the three lines
one by one.

\emph{First line.}
Put $K=\one_{\{R_n/4\leq\sqrt\rho\leq R_n\}}|\bnabla\sqrt\rho|^2$.
Fix $\bu,\bu'$, and let $\triangle_{0,\ba,\ba+\bb}$ be the triangle with vertices $0$, $\ba$
and $\ba+\bb$. It does not depend on $\bx$, and $\tri$ is its translate by $\bx$.
Since $F_n\lesssim1$, Fubini's theorem and the translation invariance of the
integral over $\bx$ give
\[
 \int_{\Rd}d\bx\,F_n(\bx,\by)\int_{\partial\tri}K
 \lesssim\int_{\partial\triangle_{0,\ba,\ba+\bb}}
  \Big(\int_{\Rd}K(\bx+\bw_0)\,d\bx\Big)|d\bw_0|
 =\perim\int_{\Rd}K ,
\]
where $|d\bw_0|$ denotes arc length. By \eqref{sizes},
$\perim^2\leq2^{2-2n}\ell^{-2}(1+|\bu|+|\bu'|)^2$. With \eqref{weight} it follows
that the first line contributes at most
\[
 C\ell\,2^{2n}\int_{\R^{2d}}\perim^2\,W(\bu,\bu')\,d\bu\,d\bu'\int_{\Rd}K
 \lesssim\ell^{-1}\int_{\{R_n/4\leq\sqrt\rho\leq R_n\}}|\bnabla\sqrt\rho|^2 .
\]

\emph{Second line.}
We apply \eqref{area} to the integrand of the second line in place of $K$. Thus
this line contributes at most
\[
 C\Big(R_n^2\int_{\{\sqrt\rho\geq R_n/4\}}|\bnu|
 +\int_{\{R_n/4\leq\sqrt\rho\leq R_n\}}|\bnabla\sqrt\rho|\,\Sigma\Big) .
\]

\emph{Third line.}
Let $K$ be as in the first line. We want to bound the contribution of the third
line by $\ell^{-1}\int_{\Rd}K$ and therefore need a second factor
$|\bnabla\sqrt\rho|$ in place of $f\sqrt\rho$. We obtain it from the fact
that $\sqrt\rho$ is at least $R_n$ at the vertex $\bx$ and at most $R_n/2$ at the
points $\bw$ that contribute. Hence $\sqrt\rho$ drops by at least $R_n/2$ on the
segment from $\bx$ to $\bw$, and the drop is bounded by the integral of
$|\bnabla\sqrt\rho|$ along the segment.

More precisely, let $\bw\in\tri$ with $R_n/4\leq\sqrt{\rho(\bw)}\leq R_n/2$,
and for $0\leq s\leq1$ let $\bw_s=\bx+s(\bw-\bx)$. Since $\sqrt\rho$ is
continuous, there are $0\leq s_0<s_1\leq1$ such that $\sqrt{\rho(\bw_s)}$
equals $R_n$ at $s=s_0$, equals $R_n/2$ at $s=s_1$, and lies between $R_n/2$ and $R_n$
for $s_0\leq s\leq s_1$. As $|\bw-\bx|\leq\perim$, it follows that
\[
 \frac{R_n}2=\sqrt{\rho(\bw_{s_0})}-\sqrt{\rho(\bw_{s_1})}
 \leq\perim\int_{s_0}^{s_1}|(\bnabla\sqrt\rho)(\bw_s)|\,ds .
\]
On the other hand, $\sqrt{\rho(\bw)}\leq R_n/2$ and
$f(\bw)=c\rho(\bw)^{1/d}\leq cR_n^{2/d}=2^{n-1}$. Therefore
\[
 f(\bw)\sqrt{\rho(\bw)}\leq2^{n-1}\,\frac{R_n}2
 \leq2^n\perim\int_{s_0}^{s_1}|(\bnabla\sqrt\rho)(\bw_s)|\,ds .
\]
We multiply by $|(\bnabla\sqrt\rho)(\bw)|$ and separate the two gradients, which
are taken at different points, by
\[
 2|(\bnabla\sqrt\rho)(\bw)|\,|(\bnabla\sqrt\rho)(\bw_s)|
 \leq|(\bnabla\sqrt\rho)(\bw)|^2+|(\bnabla\sqrt\rho)(\bw_s)|^2 .
\]
For $s_0\leq s\leq s_1$ the right side equals $K(\bw)+K(\bw_s)$, since
$\sqrt\rho$ lies between $R_n/4$ and $R_n$ at both points. This gives
\[
 |(\bnabla\sqrt\rho)(\bw)|\,f(\bw)\sqrt{\rho(\bw)}
 \leq2^n\perim\int_0^1\big(K(\bw)+K(\bw_s)\big)\,ds .
\]

Now we integrate over $\tri$ by \eqref{param}. By \eqref{sizes},
\[
 |\tri|\,\perim\leq2^{-3n}\ell^{-5/2}(1+|\bu|+|\bu'|)^3 .
\]
Hence the third line contributes at most
\[
 \begin{split}
 C\ell^{-3/2}\int_0^1ds\int_{0\leq\beta<\alpha\leq1}d\alpha\,d\beta
 &\int_{\R^{2d}}d\bu\,d\bu'\,(1+|\bu|+|\bu'|)^3\,W(\bu,\bu')\\
 &\times\int_{\Rd}d\bx\,F_n(\bx,\by)\big(K(\bw)+K(\bw_s)\big) .
 \end{split}
\]
We apply the claim with $m=3$ to each of the two summands. For
$K(\bw)$ this gives the factor
$\sqrt\ell\,(\alpha-\beta)^{-d/(d+1)}$. For $K(\bw_s)$ we note that
$\bw_s=\bx+s\alpha\ba+s\beta\bb$ is the point of $\tri$ with the
parameters $s\alpha,s\beta$ instead of $\alpha,\beta$. The claim therefore gives
the factor $\sqrt\ell\,(s\alpha-s\beta)^{-d/(d+1)}$. Thus the contribution is
at most
\[
 C\ell^{-1}\int_0^1ds\int_{0\leq\beta<\alpha\leq1}
 \frac{1+s^{-d/(d+1)}}{(\alpha-\beta)^{d/(d+1)}}\,d\alpha\,d\beta
 \int_{\Rd}K
 \lesssim\ell^{-1}\int_{\{R_n/4\leq\sqrt\rho\leq R_n\}}|\bnabla\sqrt\rho|^2 ,
\]
since $\int_0^1s^{-d/(d+1)}ds=d+1$.

Adding the contributions of the three lines, we have shown that
\[
 \begin{split}
 \mathcal E_{g,n}\lesssim{}&
  \ell^{-1}\int_{\{R_n/4\leq\sqrt\rho\leq R_n\}}|\bnabla\sqrt\rho|^2
  +R_n^2\int_{\{\sqrt\rho\geq R_n/4\}}|\bnu|\\
 &+\int_{\{R_n/4\leq\sqrt\rho\leq R_n\}}|\bnabla\sqrt\rho|\,\Sigma
 \end{split}
 \tag{\ref{perT}}
\]
for every $n\in\mathbb Z$ and each of the functions $g=g_1,\dots,g_M,q_1,\dots,q_d$.
It remains to sum this bound over $n$ and then over $g$.

\medskip
\emph{\textup{(e)} Summation over $n$.}
The left side of \eqref{perT} sums to $\mathcal E_g$. On the right side, only
the sets of integration and the factor $R_n^2$ depend on $n$. We take the sum
over $n$ under the integrals and therefore have to bound
\[
 \sum_{n\in\mathbb Z}\one_{\{R_n/4\leq\sqrt\rho\leq R_n\}}(\bx)
 \qquad\text{and}\qquad
 \sum_{n\in\mathbb Z}R_n^2\,\one_{\{\sqrt\rho\geq R_n/4\}}(\bx)
\]
for fixed $\bx\in\Rd$. For both sums we use that, by the definition of $R_n$ and
since $d\geq2$,
\[
 R_{n+1}=2^{d/2}R_n\geq2R_n .
\]

The $n$-th term of the first sum is one if
$R_n/4\leq\sqrt{\rho(\bx)}\leq R_n$ and zero otherwise. Hence the sum is the
number of all $n$ that satisfy this condition, that is,
\[
 \sqrt{\rho(\bx)}\leq R_n\leq4\sqrt{\rho(\bx)} .
\]
If there are such $n$ and $n_0$ is the smallest of them, then
$R_{n_0+3}\geq8R_{n_0}\geq8\sqrt{\rho(\bx)}$ is already too large. Thus only $n_0$,
$n_0+1$ and $n_0+2$ are possible, and
\[
 \sum_{n\in\mathbb Z}\one_{\{R_n/4\leq\sqrt\rho\leq R_n\}}(\bx)\leq3 .
\]

In the second sum only the $n$ with $R_n\leq4\sqrt{\rho(\bx)}$ contribute. Let
$n_1$ be the largest of them. The others are $n_1-j$ with $j\geq1$, and
$R_{n_1-j}\leq2^{-j}R_{n_1}\leq2^{-j}\,4\sqrt{\rho(\bx)}$. Hence
\[
 \sum_{n\in\mathbb Z}R_n^2\,\one_{\{\sqrt\rho\geq R_n/4\}}(\bx)
 =\sum_{j=0}^\infty R_{n_1-j}^2
 \leq16\rho(\bx)\sum_{j=0}^\infty4^{-j}=\frac{64}3\rho(\bx) .
\]

We multiply the first bound by $|\bnabla\sqrt\rho|^2$ and by
$|\bnabla\sqrt\rho|\,\Sigma$, the second one by $|\bnu|$, and integrate over
$\bx$. This gives
\begin{align*}
 \sum_{n\in\mathbb Z}\int_{\{R_n/4\leq\sqrt\rho\leq R_n\}}|\bnabla\sqrt\rho|^2
 &\leq3\int_{\Rd}|\bnabla\sqrt\rho|^2 ,\\
 \sum_{n\in\mathbb Z}R_n^2\int_{\{\sqrt\rho\geq R_n/4\}}|\bnu|
 &\leq\frac{64}3\int_{\Rd}\rho|\bnu| ,\\
 \sum_{n\in\mathbb Z}\int_{\{R_n/4\leq\sqrt\rho\leq R_n\}}|\bnabla\sqrt\rho|\,\Sigma
 &\leq3\int_{\Rd}|\bnabla\sqrt\rho|\,\Sigma
 \leq3\Big(\int_{\Rd}|\bnabla\sqrt\rho|^2\Big)^{1/2}\|\Sigma\|_2 ,
\end{align*}
where the last step is the Cauchy--Schwarz inequality. Together with
\eqref{perT} this proves \eqref{sumT}.

\medskip
\emph{\textup{(f)} Summation over $g$.}
By definition, $\mathcal E$ is the sum of the $\mathcal E_{g_i}$ and the
$\mathcal E_{q_k}$. By Theorem~\ref{momentum}\textup{(ii)}, the scales $\ell$
of the $g_i$ are dyadic with $\delta\leq\ell\leq1$, and at most
$C\ell^{-(d-1)/2}$ of the $g_i$ have the same scale $\ell$. Hence \eqref{sumT}
gives
\[
 \begin{split}
 \sum_{i=1}^M\mathcal E_{g_i}
 \lesssim{}&\sum_{\delta\leq\ell\leq1}\ell^{-(d+1)/2}
  \int_{\Rd}|\bnabla\sqrt\rho|^2\\
 &+\sum_{\delta\leq\ell\leq1}\ell^{-(d-1)/2}
  \bigg(\int_{\Rd}\rho|\bnu|
  +\Big(\int_{\Rd}|\bnabla\sqrt\rho|^2\Big)^{1/2}\|\Sigma\|_2\bigg) .
 \end{split}
\]
Since $\delta$ is dyadic, we can write $\ell=2^j\delta$ with $j\geq0$. For
$p=(d+1)/2$ and $p=(d-1)/2$ we have $p>0$ and thus
\[
 \sum_{\delta\leq\ell\leq1}\ell^{-p}
 \leq\delta^{-p}\sum_{j=0}^\infty2^{-jp}\lesssim\delta^{-p} .
\]
This bounds $\sum_{i=1}^M\mathcal E_{g_i}$ by the right side of \eqref{bound}.
By \eqref{sumT} with $\ell=1$ and since $\delta\leq1$, the same holds for the
$d$ terms $\mathcal E_{q_k}$. This proves \eqref{bound}.
\end{proof}

\medskip\noindent\textbf{Step 6. Assembly.}
Combining Lemmas~\ref{loclemma}, \ref{lowerlemma} and~\ref{phaselemma} with \eqref{HO}
and completing the square in $\|\Sigma\|_2$ gives
\begin{equation}\label{pre}
 \begin{split}
 &\Tr(-\bDelta)\gamma-\int_{\Rd}\frac{|\jp|^2}{\rho}\\
 &\qquad\geq\big(c^2-(L_d+C\delta^2)c^{d+2}\kappa\big)\int_{\Rd}\rho^{1+2/d}
 -C\delta^{-(d-1)/2}\int_{\Rd}\rho|\bnu|\\
 &\qquad\quad-\Big(\frac4{d^2}\int_0^\infty\eta'(t)^2t\,dt+
 C\delta^{-(d+1)/2}+C\delta^{-(d-1)}\Big)\int_{\Rd}|\bnabla\sqrt\rho|^2 .
 \end{split}
\end{equation}
Take an even real $b_0\in C_c^\infty(-1,1)$ with $\int_\R b_0^2=1$
and let
\[
 \eta(t)=\delta^{-1/2} b_0\big((\ln t+a_\delta)/\delta\big),
 \qquad a_\delta=\tfrac12\ln\int_\R e^{2\delta s} b_0(s)^2\,ds .
\]
Then $\eta$ is supported in $[1/2,2]$, \eqref{eta} holds, $a_\delta=O(\delta^2)$,
$\kappa=1+O(\delta^2)$ and $\int_0^\infty\eta'(t)^2t\,dt=\delta^{-2}\int_\R|b_0'|^2$.
Hence the coefficient of $\int_{\Rd}\rho^{1+2/d}$ in \eqref{pre} is at least $\TF-C\delta^2$.
Choose $\delta$ dyadic of order $\sqrt\eps$ with a sufficiently small
prefactor. Since $(d+1)/2\leq\max\{2,d-1\}$, this gives \eqref{result}.

\medskip\noindent\textbf{Step 7. Approximation.}
It remains to remove the assumptions of Step~1. For general $\gamma$ we
construct operators $\gamma^n$ that satisfy these assumptions, and we show
that every term in \eqref{result} for $\gamma^n$ converges to the
corresponding term for $\gamma$.

\emph{Families that are not orthogonal.}
To a family $u=(u_j)_j$ in $H^1(\Rd;\ell^2)$ we associate the Hilbert--Schmidt
operator $U:\ell^2\to L^2(\Rd)$ that maps the $j$-th unit vector to $u_j$. Then
$UU^*=\sum_j|u_j\rangle\langle u_j|$. We write $\partial_kU$ for the operator
associated in the same way with the family $(\partial_ku_j)_j$. If $\gamma=UU^*$, we may use the $u_j$ in
place of $\sqrt{\lambda_j}\varphi_j$ to compute $\Tr(-\bDelta)\gamma$, $\rho$,
$\jp$ and \eqref{vorticity}. Consider for example the first term in
\eqref{vorticity}. For every bounded measurable function $\chi$ on $\Rd$,
\[
 \int_{\Rd}\chi\sum_j\overline{\partial_ku_j}\,\partial_\ell u_j
 =\Tr\big(\chi\,(\partial_\ell U)(\partial_kU)^*\big) .
\]
The operator $(\partial_\ell U)(\partial_kU)^*$ depends only on $\gamma$, since
\[
 \langle\psi_1,(\partial_\ell U)(\partial_kU)^*\psi_2\rangle
 =\langle\partial_\ell\psi_1,\gamma\,\partial_k\psi_2\rangle ,
 \qquad \psi_1,\psi_2\in C_c^\infty(\Rd) .
\]
The other sums are treated in the same way, with $U$ in place of one or both of
the derivatives.

\emph{The approximating operators.}
Now let $u_j=\sqrt{\lambda_j}\varphi_j$. Then $\gamma=UU^*$, and
$u\in H^1(\Rd;\ell^2)$ since
$\sum_j\|u_j\|_{H^1}^2=\Tr\gamma+\Tr(-\bDelta)\gamma<\infty$. As
$C_c^\infty(\Rd)$ is dense in $H^1(\Rd)$, for every $n\geq1$ there are
$J_n\geq1$ and $u_1^n,\dots,u_{J_n}^n\in C_c^\infty(\Rd)$ with
\[
 \sum_{j\leq J_n}\|u_j^n-u_j\|_{H^1}^2+\sum_{j>J_n}\|u_j\|_{H^1}^2
 \leq\frac1n .
\]
Let $G>0$ be a fixed real Gaussian. We add the function
$u_{J_n+1}^n=G/n$ and put $u_j^n=0$ for $j>J_n+1$. Then the
families $u^n=(u_j^n)_j$ converge to $u$ in $H^1(\Rd;\ell^2)$, and the
associated operators satisfy
\[
 \|U^n-U\|_{\mathfrak S_2}^2=\sum_j\|u_j^n-u_j\|_2^2\to0 .
\]
In particular, the operator norms converge. Since
$\|U\|^2=\|\gamma\|\leq1$, the numbers $m_n=\max\{1,\|U^n\|\}$ converge to
one. We divide all $u_j^n$ by $m_n$ and keep the notation. Then we still
have $u^n\to u$ in $H^1(\Rd;\ell^2)$, and now $\|U^n\|\leq1$. Hence
$\gamma^n=U^n(U^n)^*$ satisfies $0\leq\gamma^n\leq\one$.

The operator $\gamma^n$ has the properties assumed in Step~1. Its rank is
at most $J_n+1$. Its eigenfunctions for nonzero eigenvalues are linear
combinations of $u_1^n,\dots,u_{J_n+1}^n$. They are therefore smooth and
coincide with multiples of $G$ outside a compact set. Its density is at least
$(G/(nm_n))^2>0$. By Steps~1 to~6, \eqref{result} holds for $\gamma^n$, with
a constant $C_d$ that does not depend on $n$.

\emph{Convergence of the terms.}
Let $\rho_n$, $\jp_n$ and $\bnu_n$ belong to $\gamma^n$. After passing to a
subsequence we may assume that $u^n(\bx)\to u(\bx)$ in $\ell^2$ for almost
every $\bx\in\Rd$. The convergence in $H^1(\Rd;\ell^2)$ gives
\[
 \Tr(-\bDelta)\gamma^n=\int_{\Rd}\sum_j|\bnabla u_j^n|^2
 \to\int_{\Rd}\sum_j|\bnabla u_j|^2=\Tr(-\bDelta)\gamma .
\]
Next we show that
\begin{equation}\label{strong}
 \bnabla\sqrt{\rho_n}\to\bnabla\sqrt\rho,\qquad
 \frac{\jp_n}{\sqrt{\rho_n}}\to\frac{\jp}{\sqrt\rho}\qquad
 \text{in }L^2(\Rd;\Rd) .
\end{equation}
Let $\omega_j=u_j/\sqrt\rho$ and $\omega_j^n=u_j^n/\sqrt{\rho_n}$. Since
$\sum_j\overline{u_j}\,\bnabla u_j=\frac12\bnabla\rho+i\,\jp$, we have
\[
 \bnabla\sqrt\rho+i\,\frac{\jp}{\sqrt\rho}
 =\sum_j\overline{\omega_j}\,\bnabla u_j
\]
almost everywhere. On $\{\rho=0\}$ both sides vanish, since $\bnabla\sqrt\rho=0$
almost everywhere there. The same identity holds for $\gamma^n$, and the
difference of the right sides is
\[
 \sum_j\overline{\omega_j^n}\,\big(\bnabla u_j^n-\bnabla u_j\big)
 +\sum_j\overline{\big(\omega_j^n-\omega_j\big)}\,\bnabla u_j .
\]
At each point, $\omega^n=(\omega_j^n)_j$ is a unit vector in $\ell^2$, and
$\omega=(\omega_j)_j$ is a unit vector or zero. Hence, by the Cauchy--Schwarz
inequality, the moduli of the two sums are at most
\[
 \Big(\sum_j|\bnabla u_j^n-\bnabla u_j|^2\Big)^{1/2}
 \qquad\text{and}\qquad
 2\Big(\sum_j|\bnabla u_j|^2\Big)^{1/2} .
\]
The first bound tends to zero in $L^2(\Rd)$, and so does the first sum. The
second bound belongs to $L^2(\Rd)$ and does not depend on $n$. Moreover, the
second sum tends to zero almost everywhere.
Indeed, if $\rho(\bx)>0$ and $u^n(\bx)\to u(\bx)$ in $\ell^2$, then
$\rho_n(\bx)\to\rho(\bx)>0$, and hence $\omega^n(\bx)\to\omega(\bx)$ in
$\ell^2$. On $\{\rho=0\}$ all $u_j$ vanish, so that $\bnabla u_j=0$ almost
everywhere there. By dominated convergence, the second sum tends to zero in
$L^2(\Rd)$ as well. Taking real and imaginary parts proves \eqref{strong}.

By \eqref{strong}, $\int_{\Rd}|\jp_n|^2/\rho_n$ and
$\int_{\Rd}|\bnabla\sqrt{\rho_n}|^2$ converge to the corresponding integrals for
$\gamma$. The last two terms in \eqref{vorticity} are products of two factors
that converge in $L^2(\Rd)$ by \eqref{strong}. The first term is twice the
imaginary part of the inner product in $\ell^2$ of $\partial_ku^n$ and
$\partial_\ell u^n$, which converge in $L^2(\Rd;\ell^2)$. Hence $\rho_n\bnu_n\to\rho\bnu$ in
$L^1(\Rd)$, and $\int_{\Rd}\rho_n|\bnu_n|\to\int_{\Rd}\rho|\bnu|$. Finally,
\[
 |\sqrt{\rho_n}-\sqrt\rho|\leq\Big(\sum_j|u_j^n-u_j|^2\Big)^{1/2}
\]
by the triangle inequality in $\ell^2$. Together with \eqref{strong} this shows
that $\sqrt{\rho_n}\to\sqrt\rho$ in $H^1(\Rd)$. By the Sobolev inequality,
$H^1(\Rd)$ is continuously embedded in $L^{2+4/d}(\Rd)$, and therefore
$\int_{\Rd}\rho_n^{1+2/d}\to\int_{\Rd}\rho^{1+2/d}$.

Thus all terms in \eqref{result} for $\gamma^n$ converge to those for
$\gamma$. This proves \eqref{result}.
\qed

\section{\texorpdfstring{Proof of Theorem~\ref{constant}}{Proof of Theorem 4}}\label{sec:constant}

Let $\ba=\bA+\bnabla\xi$ with finite error in \eqref{SS}. Then, by
\eqref{covkin} and $\jp=\rho\bv$,
\[
 \Tr(\bD_{\ba}\gamma \bD_{\ba})
 =\Tr(-\bDelta)\gamma-\int_{\Rd}\frac{|\jp|^2}{\rho}+\int_{\Rd}\rho\,|\bv-\ba|^2 .
\]
Since $\bD_{\ba}=e^{i\xi}\bD_{\bA}e^{-i\xi}$, we may replace $\ba$ by $\bA$ in
the left side in Lemma~\ref{loclemma} upon replacing $\gamma_t$ by
$e^{-i\xi}\gamma_te^{i\xi}$. For compactly supported smooth $\eta$ this
follows directly by the product rule since $\eta_t\varphi_j$ is bounded and
$\sqrt\rho\,\bnabla\xi\in L^2_{\loc}$. For general $\eta$ it follows for almost
every $t$ by approximation with the functions $\eta^n$ from the proof of
Lemma~\ref{loclemma} in Appendix~\ref{app:ims}, since $\bD_{\bA}$ is a closed operator.

The integrand on the left side in Lemma~\ref{loclemma} then satisfies
\[
 \Tr\big(\bD_{\bA}e^{-i\xi}\gamma_te^{i\xi}\bD_{\bA}\big)-t^2\Tr\gamma_t
 \geq-\Tr\,\eta_t(t^2-\bD_{\bA}^2)_+\eta_t
 \geq-L_dt^{d+2}\int_{\Rd}\eta_t^2 .
\]
The first bound follows, as in Section~\ref{sec:loc}, from
$\bD_{\bA}^2-t^2\geq-(t^2-\bD_{\bA}^2)_+$ and from
$e^{-i\xi}\gamma_te^{i\xi}=\eta_t\,e^{-i\xi}\gamma e^{i\xi}\,\eta_t$ with
$0\leq e^{-i\xi}\gamma e^{i\xi}\leq\one$. The second bound is
Lemma~\ref{landaulemma} in Appendix~\ref{app:landau}.

We integrate this bound with respect to $dt/t$. As in \eqref{pu}, the
substitution $s=t/f(\bx)$ gives the pointwise identity
\[
 \int_0^\infty t^{d+2}\eta_t(\bx)^2\,\dt=\kappa f(\bx)^{d+2}
 =\kappa c^{d+2}\rho(\bx)^{1+2/d} ,
\]
where $\kappa=\int_0^\infty\eta(t)^2t^{d+1}dt$.
Inserting the result into Lemma~\ref{loclemma}, we obtain
\[
 \Tr(\bD_{\ba}\gamma \bD_{\ba})
 \geq\big(c^2-\kappa L_dc^{d+2}\big)\int_{\Rd}\rho^{1+2/d}
 -\frac4{d^2}\int_0^\infty\eta'(t)^2t\,dt\int_{\Rd}|\bnabla\sqrt\rho|^2 .
\]
We choose $c$ as in \eqref{opt} and insert the expression for
$\Tr(\bD_{\ba}\gamma \bD_{\ba})$ from the beginning of the proof. This gives
\[
 \begin{split}
 \Tr(-\bDelta)\gamma-\int_{\Rd}\frac{|\jp|^2}{\rho}
 \geq{}&\TF\kappa^{-2/d}\int_{\Rd}\rho^{1+2/d}
   -\frac4{d^2}\int_0^\infty\eta'(t)^2t\,dt\int_{\Rd}|\bnabla\sqrt\rho|^2\\
 &-\int_{\Rd}\rho\,|\bv-\bA-\bnabla\xi|^2 .
 \end{split}
\]
Taking the infimum over $\bA$ and $\xi$ proves \eqref{SS}.

It remains to show that the last term in \eqref{SS} can be omitted in the two
cases of the theorem. First let $\widetilde{\bv}\in L^1_{\loc}(\Rd;\Rd)$ be an
extension of $\bv$ from $\{\rho>0\}$ with constant distributional curl, that is,
\[
 \partial_k\widetilde{v}_\ell-\partial_\ell\widetilde{v}_k=b_{k\ell}\in\R
 \qquad(1\leq k,\ell\leq d).
\]
Let $\bA$ be the real linear vector field with the components
\[
 A_\ell(\bx)=\frac12\sum_{k=1}^d b_{k\ell}x_k\qquad(1\leq\ell\leq d).
\]
Since $b_{\ell k}=-b_{k\ell}$, we have
$\partial_kA_\ell-\partial_\ell A_k=\frac12(b_{k\ell}-b_{\ell k})=b_{k\ell}$.
Hence $\bw=\widetilde{\bv}-\bA\in L^1_{\loc}(\Rd;\Rd)$ has zero distributional curl.

\begin{claim}
There is a function $\xi\in W^{1,1}_{\loc}(\Rd;\R)$ with $\bw=\bnabla\xi$.
\end{claim}

\begin{proof}[Proof of the claim]
By mollification we find smooth vector fields $\bw^n:\Rd\to\Rd$ with zero curl
and $\bw^n\to\bw$ in $L^1_{\loc}(\Rd;\Rd)$. By the Poincar\'e lemma,
$\bw^n=\bnabla\xi^n$ with smooth functions $\xi^n:\Rd\to\R$, which we normalize
by $\int_{\{|\bx|<1\}}\xi^n=0$. For every ball $B$ of radius at least one centered at the
origin, the Poincar\'e inequality gives
\[
 \int_B|\xi^n-\xi^m|\leq C_B\int_B|\bw^n-\bw^m| .
\]
Hence the $\xi^n$ form a Cauchy sequence in $W^{1,1}(B)$ for each $B$, and their
limit $\xi$ satisfies $\bnabla\xi=\bw$.
\end{proof}

Since $\widetilde{\bv}=\bv$ on $\{\rho>0\}$, the claim gives
$\bv=\bA+\bnabla\xi$ almost everywhere on this set, and
\[
 \int_{\Rd}\rho\,|\bv-\bA-\bnabla\xi|^2=0 .
\]
Thus the infimum in \eqref{SS} is zero.

Now let $d=1$. Then the vector fields $\bv$, $\jp$ and $\bA$ are real functions,
which we denote by $v$, $j^{\mathrm p}$ and $A$. By \eqref{HO},
$\sqrt\rho\in H^1(\R)$, so $\rho$ is continuous and
the open set $\{\rho>0\}$ is the disjoint union of countably many open
intervals $I$. On each $I$, $\rho$ is bounded below on compact subsets,
and $|j^{\mathrm p}|\leq\sqrt\rho\,(\sum_j\lambda_j|\partial_x\varphi_j|^2)^{1/2}$ by
Cauchy--Schwarz. Hence $v\in L^2_{\loc}(I)$. In each $I$ fix a point
$x_I$, and define the real function $\xi$ on $\R$ by
\[
 \xi(x)=\int_{x_I}^x v(y)\,dy\quad\text{for }x\in I,\qquad
 \xi(x)=0\quad\text{if }\rho(x)=0 .
\]
The integral exists, since $v$ is integrable on the compact interval
$[x_I,x]$, or $[x,x_I]$ if $x<x_I$, which lies in $I$. Thus $\xi$ is locally absolutely continuous on
each $I$ with $\partial_x\xi=v$ there. Let
\[
 \widetilde{\varphi}_j=e^{-i\xi}\varphi_j,\qquad
 \widetilde{\gamma}=\sum_j\lambda_j|\widetilde{\varphi}_j\rangle\langle\widetilde{\varphi}_j|
 =e^{-i\xi}\gamma e^{i\xi} .
\]
Multiplication by $e^{-i\xi}$ is unitary, so $0\leq\widetilde{\gamma}\leq\one$
and $\widetilde{\gamma}$ has the density $\rho$.

We claim that $\widetilde{\varphi}_j\in H^1(\R)$. On each $I$, the function
$\varphi_j\in H^1(\R)$ is bounded and $e^{-i\xi}\in H^1_{\loc}(I)$,
so the product rule gives
\[
 \partial_x\widetilde{\varphi}_j=e^{-i\xi}(\partial_x\varphi_j-iv\varphi_j)
 =ie^{-i\xi}D_v\varphi_j\qquad\text{on }I .
\]
Let $g_j$ be this function on $\{\rho>0\}$ and $g_j=0$ on
$\{\rho=0\}$. Then $g_j\in L^2(\R)$, since
$\sum_j\lambda_j\|g_j\|_2^2\leq\Tr(D_v\gamma D_v)$.

Next, $\widetilde{\varphi}_j$ is continuous on $\R$. On each $I$ this
holds because $\varphi_j\in H^1(\R)$ and $\xi$ are continuous there. Now
let $\rho(x_0)=0$. Since $\rho\geq\lambda_j|\varphi_j|^2$, we have
\[
 |\widetilde{\varphi}_j(x)|=|\varphi_j(x)|\leq\sqrt{\rho(x)/\lambda_j}
 \qquad\text{for all }x\in\R .
\]
The right side vanishes at $x_0$ and is continuous, since $\rho$ is.
Hence $\widetilde{\varphi}_j(x_0)=0$ and
$\widetilde{\varphi}_j(x)\to0$ as $x\to x_0$, although $\xi$ need not
have a limit at $x_0$. On
the closure of each bounded $I$, $\widetilde{\varphi}_j$ is therefore
absolutely continuous and vanishes at the endpoints, so that
$\int_Ig_j=0$. Summing over the intervals between two points $x<y$, we
obtain $\widetilde{\varphi}_j(y)-\widetilde{\varphi}_j(x)=\int_x^yg_j$. Hence
$\widetilde{\varphi}_j\in H^1(\R)$ with $\partial_x\widetilde{\varphi}_j=g_j$, which proves the
claim.

By \eqref{rhoj}, the paramagnetic current of $\widetilde{\gamma}$ is
\[
 \widetilde{j}^{\mathrm p}
 =\sum_j\lambda_j\operatorname{Im}\big(\overline{\widetilde{\varphi}_j}\,
   \partial_x\widetilde{\varphi}_j\big)
 =\sum_j\lambda_j\operatorname{Im}\big(\overline{\varphi_j}\,
   (\partial_x\varphi_j-iv\varphi_j)\big)
 =j^{\mathrm p}-\rho v=0
\]
on $\{\rho>0\}$, by the formula for $\partial_x\widetilde{\varphi}_j$ on
each $I$. It also vanishes on $\{\rho=0\}$, where
$\partial_x\widetilde{\varphi}_j=g_j=0$. Since $\partial_x\varphi_j=0$
almost everywhere on the set $\{\rho=0\}$, where $\varphi_j$ vanishes, the
kinetic energy of $\widetilde{\gamma}$ is
\[
 \Tr(-\bDelta)\widetilde{\gamma}=\sum_j\lambda_j\|g_j\|_2^2
 =\Tr(D_v\gamma D_v)
 =\Tr(-\bDelta)\gamma-\int_\R\frac{|j^{\mathrm p}|^2}{\rho}
\]
by \eqref{HO}.

Now apply \eqref{SS} with $d=1$ to $\widetilde{\gamma}$. Its density is
$\rho$, and its current and hence its velocity vanish. With
$\kappa=\int_0^\infty\eta(t)^2t^2dt$, this gives
\[
 \begin{split}
 \Tr(-\bDelta)\widetilde{\gamma}
 \geq{}&C_1^{\rm TF}\kappa^{-2}\int_\R\rho^3
   -4\int_0^\infty\eta'(t)^2t\,dt\int_\R|\partial_x\sqrt\rho|^2\\
 &-\inf_{A,\xi}\int_\R\rho\,|A+\partial_x\xi|^2 .
 \end{split}
\]
The infimum is zero, since the integral is nonnegative and vanishes for
$A=0$ and $\xi=0$. By the previous display, the left side equals
$\Tr(-\bDelta)\gamma-\int_\R|j^{\mathrm p}|^2/\rho$. The result is
\eqref{SS} for $\gamma$ without the last term.
\qed

\section{Proof of the Remark}\label{sec:remark}

We have $\varphi_j\in W^{1,1}_{\loc}$ and $|\bnabla\sqrt\rho|\leq(\sum_j\lambda_j|\bD_{\bA}\varphi_j|^2)^{1/2}$. Cut
off the $\varphi_j$ at large distances and truncate them by multiplication
with $\min\{1,m/\sqrt\rho\}$. These approximations converge in the
magnetic form norm, since the derivative of the truncation factor
contributes at most $\one_{\{\sqrt\rho>m\}}|\bnabla\sqrt\rho|$. The
resulting functions are bounded with compact support and belong to
$H^1$, and the limit argument in Step~7 of Section~\ref{sec:main} applies with $\bD_{\bA}\varphi_j$ in
place of $\bnabla\varphi_j$. Both cutoffs multiply all $\varphi_j$ by a common
function of modulus at most one, preserving the Pauli bound.
\qed

\appendix
\section{Continuous IMS localization}\label{app:ims}

In this appendix we prove Lemma~\ref{loclemma}. As in Section~\ref{sec:loc} we
write $f=c\rho^{1/d}$ and, for $t>0$, $\eta_t(\bx)=\eta(t/f(\bx))$, with
$\eta_t=0$ at $f=0$. The
function $\eta$ is locally absolutely continuous and satisfies \eqref{eta}, and
the two integrals in \eqref{MJ} are finite.
For a measurable vector field $\ba:\Rd\to\Rd$ with
$\sqrt\rho\,\ba\in L^2(\Rd;\Rd)$ we have to show that
\[
 \begin{split}
 &\int_0^\infty\Tr(\bD_{\ba}^2-t^2)\gamma_t\,\dt\\
 &\qquad=\Tr(\bD_{\ba}\gamma \bD_{\ba})
   +\frac{4}{d^2}\int_0^\infty\eta'(t)^2t\,dt\int_{\Rd}|\bnabla\sqrt\rho|^2
   -c^2\int_{\Rd}\rho^{1+2/d} ,
 \end{split}
 \tag{\ref{ims}}
\]
where $\Tr(\bD_{\ba}^2-t^2)\gamma_t$ stands for
$\Tr(\bD_{\ba}\gamma_t\bD_{\ba})-t^2\Tr\gamma_t$.

\begin{proof}[Proof of Lemma~\ref{loclemma}]
The identity \eqref{ims} rests on the IMS localization formula. For real
functions $\chi_1,\dots,\chi_N$ with $\sum_{i=1}^N\chi_i(\bx)^2=1$ for all
$\bx\in\Rd$ it states that
\[
 \sum_{i=1}^N\|\bD_{\ba}(\chi_i\psi)\|_2^2
 =\|\bD_{\ba}\psi\|_2^2+\sum_{i=1}^N\|\psi\,\bnabla\chi_i\|_2^2
\]
for every $\psi$ in the form domain, or equivalently
$\sum_{i=1}^N\chi_i\bD_{\ba}^2\chi_i=\bD_{\ba}^2+\sum_{i=1}^N|\bnabla\chi_i|^2$. The cross
terms cancel because the $\chi_i$ are real and
$\sum_{i=1}^N\chi_i(\bx)(\bnabla\chi_i)(\bx)=0$.

In our case the partition of unity is continuous,
$\int_0^\infty\eta_t(\bx)^2\,dt/t=1$ if $\rho(\bx)>0$. We first prove the
corresponding formula for smooth $\eta$.

\begin{claim}
Let $\eta\in C_c^\infty(0,\infty)$ satisfy \eqref{eta}, and let
$\varphi\in H^1(\Rd)$. Suppose that there is a constant $C_\varphi$ such that
$|\varphi(\bx)|^2\leq C_\varphi\,\rho(\bx)$ for almost every $\bx\in\Rd$. Then
\begin{equation}\label{imsformula}
 \int_0^\infty\|\bD_{\ba}(\eta_t\varphi)\|_2^2\dt
 =\|\bD_{\ba}\varphi\|_2^2
  +\int_0^\infty\|\varphi\,\bnabla\eta_t\|_2^2\dt .
\end{equation}
\end{claim}

\begin{proof}[Proof of the claim]
Since $\sqrt\rho\,\ba\in L^2(\Rd;\Rd)$, the bound on $\varphi$ gives
$\varphi\,\ba\in L^2(\Rd;\mathbb C^d)$, and thus
$\bD_{\ba}\varphi\in L^2(\Rd;\mathbb C^d)$. For fixed $t$, $\eta_t$ is a smooth
function of $\rho$ that vanishes for small and for large $\rho$. Hence
$\eta_t$ is bounded, $\bnabla\eta_t$ is a bounded multiple of
$\bnabla\sqrt\rho$, and $\varphi$ is bounded on the support of $\eta_t$, since
$\rho$ is bounded there and $|\varphi|^2\leq C_\varphi\,\rho$. Thus
$\eta_t\varphi\in H^1(\Rd)$ and, for almost every $\bx\in\Rd$,
\[
 \bD_{\ba}(\eta_t\varphi)(\bx)
 =\eta_t(\bx)(\bD_{\ba}\varphi)(\bx)-i\varphi(\bx)(\bnabla\eta_t)(\bx) .
\]
Since $\ba$ is real,
\[
 \operatorname{Re}\Big(\overline{(D_{\ba,k}\varphi)(\bx)}\,
   \big(-i\varphi(\bx)\big)\Big)
 =\operatorname{Re}\Big(\varphi(\bx)\,
   \overline{(\partial_k\varphi)(\bx)}\Big)
 =\tfrac12\big(\partial_k|\varphi|^2\big)(\bx) ,
\]
and expanding the square gives
\[
 \begin{split}
 |\bD_{\ba}(\eta_t\varphi)(\bx)|^2
 ={}&\eta_t(\bx)^2|(\bD_{\ba}\varphi)(\bx)|^2
   +|\varphi(\bx)|^2|(\bnabla\eta_t)(\bx)|^2\\
 &+\tfrac12\big(\bnabla|\varphi|^2\big)(\bx)\cdot
   \big(\bnabla\eta_t^2\big)(\bx) .
 \end{split}
\]
Let $\rho(\bx)>0$. We integrate this identity with respect to $dt/t$. The first
term on the right gives $|(\bD_{\ba}\varphi)(\bx)|^2$ by \eqref{pu}. For the
last term, note that $f=c\rho^{1/d}$ and thus
\[
 \frac{(\bnabla f)(\bx)}{f(\bx)}
 =\frac2d\,\frac{(\bnabla\sqrt\rho)(\bx)}{\sqrt{\rho(\bx)}}
\]
and hence
\[
 \sqrt{\rho(\bx)}\,(\bnabla\eta_t)(\bx)
 =-\frac2d\,\frac t{f(\bx)}\,\eta'\Big(\frac t{f(\bx)}\Big)
   (\bnabla\sqrt\rho)(\bx) .
\]
The substitution $s=t/f(\bx)$ therefore gives
\[
 \int_0^\infty\big(\bnabla\eta_t^2\big)(\bx)\dt
 =2\int_0^\infty\eta_t(\bx)(\bnabla\eta_t)(\bx)\dt
 =-\frac4d\,\frac{(\bnabla\sqrt\rho)(\bx)}{\sqrt{\rho(\bx)}}
  \int_0^\infty\eta(s)\eta'(s)\,ds=0 ,
\]
so the last term drops out. We have shown that
\[
 \int_0^\infty|\bD_{\ba}(\eta_t\varphi)(\bx)|^2\dt
 =|(\bD_{\ba}\varphi)(\bx)|^2
  +\int_0^\infty|\varphi(\bx)|^2|(\bnabla\eta_t)(\bx)|^2\dt
\]
for almost every $\bx\in\Rd$ with $\rho(\bx)>0$. For almost every $\bx$ with
$\rho(\bx)=0$ both sides are zero, since there $\varphi$ vanishes by
assumption, and hence so does $\bnabla\varphi$. We integrate this identity over
$\bx\in\Rd$ and interchange the integrals over $\bx$ and $t$, which is allowed
since the integrands are nonnegative. This gives \eqref{imsformula}.
\end{proof}

We now deduce \eqref{ims} for $\eta\in C_c^\infty(0,\infty)$. The claim applies
to $\varphi=\varphi_j$, since $|\varphi_j(\bx)|^2\leq\rho(\bx)/\lambda_j$ by
the definition of $\rho$. We multiply \eqref{imsformula} by $\lambda_j$
and sum over $j$. The left side becomes the integral of
$\Tr(\bD_{\ba}\gamma_t\bD_{\ba})$ and the first term on the right becomes
$\Tr(\bD_{\ba}\gamma \bD_{\ba})$. Since
$\sum_j\lambda_j|\varphi_j(\bx)|^2=\rho(\bx)$, the same substitution as above gives
\[
 \int_0^\infty\sum_j\lambda_j\|\varphi_j\bnabla\eta_t\|_2^2\dt
 =\int_0^\infty\!\!\int_{\Rd}\rho\,|\bnabla\eta_t|^2\dt
 =\frac4{d^2}\int_0^\infty\eta'(s)^2s\,ds\int_{\Rd}|\bnabla\sqrt\rho|^2 .
\]
Finally, by \eqref{pu} we have
\begin{equation}\label{tsquare}
 \int_0^\infty t^2\Tr\gamma_t\,\dt=c^2\int_{\Rd}\rho^{1+2/d} ,
\end{equation}
which gives \eqref{ims}.

It remains to treat general $\eta$. Since \eqref{tsquare} holds for every $\eta$
satisfying \eqref{eta}, it suffices to show that
\begin{equation}\label{imsgeneral}
 \begin{split}
 \int_0^\infty\Tr(\bD_{\ba}\gamma_t\bD_{\ba})\dt
 ={}&\int_0^\infty\eta(t)^2\dt\;\Tr(\bD_{\ba}\gamma\bD_{\ba})\\
 &+\frac4{d^2}\int_0^\infty\eta'(t)^2t\,dt\int_{\Rd}|\bnabla\sqrt\rho|^2 ,
 \end{split}
\end{equation}
where the first integral on the right equals one by \eqref{eta}. For
$\eta\in C_c^\infty(0,\infty)$ this holds even without the normalization
\eqref{eta}. Indeed, \eqref{eta} was used only for the first term on the right
side of \eqref{imsformula}, and since $dt/t$ is invariant under dilations,
\[
 \int_0^\infty\eta_t(\bx)^2\dt=\int_0^\infty\eta(t)^2\dt
 \qquad\text{if }\rho(\bx)>0 .
\]

We approximate $\eta$ by such functions. Write $\eta(t)=\beta(\ln t)$ with
$\beta:\R\to\R$. The substitution $t=e^s$ gives
\[
 \int_0^\infty\eta(t)^2\dt=\int_\R\beta(s)^2\,ds,\qquad
 \int_0^\infty\eta'(t)^2t\,dt=\int_\R\beta'(s)^2\,ds .
\]
Both integrals are finite by \eqref{eta} and \eqref{MJ}, so
$\beta\in H^1(\R)$. Since $C_c^\infty(\R)$ is dense in $H^1(\R)$, there are
$\beta^n\in C_c^\infty(\R)$ with $\beta^n\to\beta$ in $H^1(\R)$. Let
$\eta^n(t)=\beta^n(\ln t)$. Then $\eta^n\in C_c^\infty(0,\infty)$,
and as for $\eta_t$ we put $\eta^n_t(\bx)=\eta^n(t/f(\bx))$. We apply
\eqref{imsgeneral} to the differences $\eta^n-\eta^m$ and obtain
\[
 \begin{split}
 &\int_0^\infty\sum_j\lambda_j
  \big\|\bD_{\ba}(\eta^n_t\varphi_j)
   -\bD_{\ba}(\eta^m_t\varphi_j)\big\|_2^2\dt\\
 &\qquad\leq\Big(\Tr(\bD_{\ba}\gamma\bD_{\ba})
  +\frac4{d^2}\int_{\Rd}|\bnabla\sqrt\rho|^2\Big)
  \|\beta^n-\beta^m\|_{H^1(\R)}^2 .
 \end{split}
\]
The right side tends to zero as $n,m\to\infty$. Hence the functions
$\bD_{\ba}(\eta^n_t\varphi_j)$ of $\bx$, $t$ and $j$ form a Cauchy sequence
in the norm $(\int_0^\infty\sum_j\lambda_j\|\cdot\|_2^2\,dt/t)^{1/2}$ and
converge to some $\boldsymbol\Psi_{t,j}$. After passing to a subsequence, we
have $\bD_{\ba}(\eta^n_t\varphi_j)\to\boldsymbol\Psi_{t,j}$ in
$L^2(\Rd;\mathbb C^d)$ for almost every $t$ and all $j$.

We claim that $\boldsymbol\Psi_{t,j}=\bD_{\ba}(\eta_t\varphi_j)$. By the Sobolev
inequality in one dimension,
\[
 \sup_{\bx\in\Rd}|\eta^n_t(\bx)-\eta_t(\bx)|
 \leq\sup_{s\in\R}|\beta^n(s)-\beta(s)|
 \leq\|\beta^n-\beta\|_{H^1(\R)}\to0 .
\]
As $\varphi_j$ and $\varphi_j\,\ba$ are in $L^2$, it follows that
\[
 \begin{split}
 \eta^n_t\varphi_j&\to\eta_t\varphi_j,\\
 -i\bnabla(\eta^n_t\varphi_j)
 =\bD_{\ba}(\eta^n_t\varphi_j)+\eta^n_t\varphi_j\,\ba
 &\to\boldsymbol\Psi_{t,j}+\eta_t\varphi_j\,\ba
 \end{split}
\]
in $L^2$ for almost every $t$ and all $j$. Since the gradient is a closed
operator, the function $\eta_t\varphi_j$ belongs to $H^1(\Rd)$ and
$-i\bnabla(\eta_t\varphi_j)=\boldsymbol\Psi_{t,j}+\eta_t\varphi_j\,\ba$, which is
the assertion.

Finally, we apply \eqref{imsgeneral} to $\eta^n$ and let $n\to\infty$. The
left side converges to the integral of
$\sum_j\lambda_j\|\bD_{\ba}(\eta_t\varphi_j)\|_2^2=\Tr(\bD_{\ba}\gamma_t\bD_{\ba})$,
and the right side converges since $\beta^n\to\beta$ in $H^1(\R)$. This
proves \eqref{imsgeneral}, and hence \eqref{ims}, for general $\eta$.
\end{proof}

\section{A diagonal bound for constant magnetic fields}\label{app:landau}

For linear vector potentials the semiclassical bound holds pointwise on
the diagonal, without errors.

\begin{lemma}\label{landaulemma}
Let $\bA$ be a real linear vector field on $\Rd$ and let $t>0$. Then the
integral kernel of $(t^2-\bD_{\bA}^2)_+$ satisfies
\begin{equation}\label{landau}
 (t^2-\bD_{\bA}^2)_+(\bx,\bx)\leq L_d t^{d+2}
\end{equation}
for every $\bx\in\Rd$.
\end{lemma}

\begin{proof}
A change of gauge $\bA\mapsto\bA+\bnabla\xi$ replaces $\bD_{\bA}$ by
$e^{i\xi}\bD_{\bA}e^{-i\xi}$. It multiplies the kernel of
$(t^2-\bD_{\bA}^2)_+$ by $e^{i\xi(\bx)-i\xi(\by)}$ and does not change its
diagonal. Next let $\bQ$ be an orthogonal matrix and replace $\bA$ by
the linear field $\bx\mapsto\bQ\bA(\bQ^\top\bx)$. This conjugates
$\bD_{\bA}^2$ by the unitary map $\psi\mapsto\psi(\bQ^\top\,\cdot\,)$, so
the new kernel at $(\bx,\by)$ is the old kernel at
$(\bQ^\top\bx,\bQ^\top\by)$. Its diagonal takes the same values, only at
rotated points. Since \eqref{landau} is claimed for every $\bx$, it
suffices to prove it after such changes of gauge and of coordinates.

Write $\bA(\bx)=\bN\bx$ with a real $d\times d$ matrix $\bN$, and split
$\bN=\bN_{\mathrm s}+\bN_{\mathrm a}$ into its symmetric part
$\bN_{\mathrm s}=(\bN+\bN^\top)/2$ and its antisymmetric part
$\bN_{\mathrm a}=(\bN-\bN^\top)/2$. Then
$\bN_{\mathrm s}\bx=\bnabla\big(\frac12\,\bx\cdot\bN_{\mathrm s}\bx\big)$.
The change of gauge with
$\xi=-\frac12\,\bx\cdot\bN_{\mathrm s}\bx$ therefore replaces $\bA$ by
$\bx\mapsto\bN_{\mathrm a}\bx$. The replacement by
$\bQ\bA(\bQ^\top\bx)$ above turns $\bN_{\mathrm a}$ into
$\bQ\bN_{\mathrm a}\bQ^\top$. A real antisymmetric matrix is normal with
purely imaginary eigenvalues $\pm ib_k/2$, $b_k>0$, $k=1,\dots,m$, and
possibly $0$. Hence for a suitable orthogonal $\bQ$, the matrix
$\bQ\bN_{\mathrm a}\bQ^\top$ is the direct sum of the $m$ blocks
\[
 \frac{b_k}2\begin{pmatrix}0&-1\\1&0\end{pmatrix}
\]
and a zero block of size $d-2m$. The $k$-th block gives the pair
$\frac{b_k}2(-x_{2k},x_{2k-1})$ of components of $\bA$. Adding the gradient
$\frac{b_k}2(x_{2k},x_{2k-1})$ of $\frac{b_k}2x_{2k-1}x_{2k}$ turns it into
$(0,b_kx_{2k-1})$. We may thus assume that $\bA$ consists of the $m$ pairs
$(0,b_kx_{2k-1})$ and $d-2m$ zero components.

Then
\[
 \bD_{\bA}^2=\sum_{k=1}^m\big(-\partial_{2k-1}^2+(-i\partial_{2k}-b_kx_{2k-1})^2\big)
 -\sum_{\ell>2m}\partial_\ell^2 ,
\]
and the terms of both sums commute, since they act in different
variables. Let
\[
 (\mathcal F\psi)(x_1,\dots,x_{2k-1},p,x_{2k+1},\dots,x_d)
 =\frac1{\sqrt{2\pi}}\int_\R e^{-ipx_{2k}}\,\psi(\bx)\,dx_{2k}
\]
be the Fourier transform in $x_{2k}$, with the other variables fixed.
Since $\mathcal F(-i\partial_{2k}\psi)=p\,\mathcal F\psi$, it turns the
$k$-th term of the first sum into the harmonic oscillator
\[
 \mathcal F\big(-\partial_{2k-1}^2+(-i\partial_{2k}-b_kx_{2k-1})^2\big)
 \mathcal F^{-1}
 =-\partial_{2k-1}^2+b_k^2(x_{2k-1}-p/b_k)^2
\]
in $x_{2k-1}$, for each fixed $p\in\R$. It has eigenvalues
$(2n+1)b_k$, $n\in\N_0$, and normalized eigenfunctions
\[
 b_k^{1/4}h_n\big(\sqrt{b_k}\,x_{2k-1}-p/\sqrt{b_k}\big),
\]
where $h_n$ are the real Hermite functions. For $n\in\N_0$ let
$\Pi_{k,n}$ be the operator such that $\mathcal F\Pi_{k,n}\mathcal F^{-1}$
is, for each fixed $p$, the orthogonal projection in $x_{2k-1}$ onto this
eigenfunction. Then $\Pi_{k,n}$ is the orthogonal projection onto the
eigenspace of the $k$-th term for the eigenvalue $(2n+1)b_k$. This
eigenspace, the $n$-th Landau level, is infinite-dimensional. Since the
eigenfunctions above form an orthonormal basis for each $p$, the
$\Pi_{k,n}$, $n\in\N_0$, are mutually orthogonal and add up to $\one$.
Conjugating back with $\mathcal F$, we see that $\Pi_{k,n}$ acts only in
the variables $x_{2k-1},x_{2k}$, with the kernel
\[
 \frac{b_k^{1/2}}{2\pi}\int_\R e^{ip(x_{2k}-y_{2k})}\,
 h_n\big(\sqrt{b_k}\,x_{2k-1}-p/\sqrt{b_k}\big)\,
 h_n\big(\sqrt{b_k}\,y_{2k-1}-p/\sqrt{b_k}\big)\,dp .
\]
On the diagonal, the substitution $s=\sqrt{b_k}\,x_{2k-1}-p/\sqrt{b_k}$
and $\|h_n\|_2=1$ show that it equals $b_k/(2\pi)$.

For $n=(n_1,\dots,n_m)\in\N_0^m$ put
\[
 \Pi_n=\Pi_{1,n_1}\Pi_{2,n_2}\cdots\Pi_{m,n_m} .
\]
Since the terms in the decomposition of $\bD_{\bA}^2$ commute, the $\Pi_n$
are orthogonal projections with $\sum_{n\in\N_0^m}\Pi_n=\one$, and
\[
 \bD_{\bA}^2\,\Pi_n
 =\Big(\sum_{k=1}^m(2n_k+1)b_k-\sum_{\ell>2m}\partial_\ell^2\Big)\Pi_n .
\]
Hence
\[
 (t^2-\bD_{\bA}^2)_+
 =\sum_{n\in\N_0^m}\Pi_n\Big(t^2-\sum_{k=1}^m(2n_k+1)b_k
   +\sum_{\ell>2m}\partial_\ell^2\Big)_+ .
\]
In the $n$-th term, $\Pi_n$ acts in the variables $x_1,\dots,x_{2m}$ and
the second factor in the variables $x_\ell$, $\ell>2m$. Its kernel is
therefore the product of the kernels of $\Pi_{1,n_1},\dots,\Pi_{m,n_m}$
and of the second factor. By Fourier transformation in the variables
$x_\ell$, $\ell>2m$, with dual variable
$\bp=(p_\ell)_{\ell>2m}\in\R^{d-2m}$, the kernel of the second factor is
\[
 \int_{\R^{d-2m}}e^{i\sum_{\ell>2m}p_\ell(x_\ell-y_\ell)}
 \Big(t^2-|\bp|^2-\sum_{k=1}^m(2n_k+1)b_k\Big)_+
 \frac{d\bp}{(2\pi)^{d-2m}} .
\]
On the diagonal the exponential equals one, and each $\Pi_{k,n_k}$
contributes the factor $b_k/(2\pi)$. Hence the left side of
\eqref{landau} equals
\[
 \Big(\prod_{k=1}^m\frac{b_k}{2\pi}\Big)
 \int_{\R^{d-2m}}\sum_{n\in\N_0^m}
 \Big(t^2-|\bp|^2-\sum_{k=1}^m(2n_k+1)b_k\Big)_+
 \frac{d\bp}{(2\pi)^{d-2m}} .
\]
Let $F\geq0$ be convex and integrable on $[0,\infty)$, and let $b>0$.
The value of $F$ at the midpoint of $[2nb,(2n+2)b]$ is at most its mean
over this interval. Summing over $n$ gives
\begin{equation}\label{midpoint}
 \frac{b}{2\pi}\sum_{n\geq0}F((2n+1)b)
 \leq \frac1{4\pi}\int_0^\infty F(s)\,ds
 =\frac1{(2\pi)^2}\int_{\R^2} F(|\bp|^2)\,d\bp .
\end{equation}
For each $k$, the expression above is of the form
$\sum_{n_k\geq0}\frac{b_k}{2\pi}F((2n_k+1)b_k)$, where $F$ is a sum of
integrals of functions $s\mapsto(\tau-s)_+$ with $\tau\in\R$, and hence
convex. Applying \eqref{midpoint} for $k=1,\dots,m$ in turn bounds the
left side of \eqref{landau} by
\[
 (2\pi)^{-d}\int_{\Rd}(t^2-|\bp|^2)_+\,d\bp=L_dt^{d+2} . \qedhere
\]
\end{proof}

For $d=2$, Lemma~\ref{landaulemma} is the bound
$\frac{b}{2\pi}\sum_{n\geq0}(t^2-(2n+1)b)_+\leq t^4/(8\pi)$ for the Landau
Hamiltonian, with the semiclassical value on the right. This is the case of Riesz
means of order one in \cite[Prop.~4.2]{FLW}, which is proved there by the
same midpoint argument. Frank, Loss and Weidl combine it with the
diagonal value $b/(2\pi)$ of the Landau level projections and the
Berezin--Lieb inequality to obtain a Berezin--Li--Yau inequality for the
Dirichlet Laplacian with constant magnetic field \cite[Cor.~4.4]{FLW}.

\section{Circulation around a triangle}\label{app:triangle}

In this appendix we make the assumptions of Step~1 of Section~\ref{sec:main}
and use the notation of that section. In particular, $\rho>0$ everywhere, and
$\rho$, $\sqrt\rho$, $\bv$ and $\bnu$ are smooth.

\begin{lemma}\label{triangle}
Under the assumptions of Step~1 of Section~\ref{sec:main}, let $\tri$ be the
triangle with vertices $\bx,\bz,\by\in\Rd$ and perimeter $\perim$. Let $\Sigma$
be as in Step~4 of that section and, as there, let
\[
 h(\tri)=\abs{1-\exp\Big(i\oint_{\partial\tri}\bv\cdot d\bw\Big)}.
\]
If $0<R\leq\sqrt{\rho(\bx)}$, then
\begin{equation}\label{loop}
 \begin{split}
 &R^2 h(\tri)\leq \frac{32}3\bigg(\perim\int_{\partial\tri}
     \one_{\{R/2\leq\sqrt\rho\leq R\}}|\bnabla\sqrt\rho|^2\\
   &\qquad+ R^2\int_{\tri} \one_{\{\sqrt\rho\geq R/4\}}|\bnu|\\
   &\qquad+\int_{\tri} \one_{\{R/4\leq\sqrt\rho\leq R/2\}}
     |\bnabla\sqrt\rho|\,\big(\Sigma+Cf\sqrt\rho\big)\bigg) ,
 \end{split}
\end{equation}
where $f=c\rho^{1/d}$ and $C$ depends only on $d$ and, in particular, not on
$\eta$. Here the first integral is with respect to arc length on
$\partial\tri$, and the other two are with respect to two-dimensional
area measure on the plane triangle $\tri$.
\end{lemma}

\begin{proof}
\emph{Pointwise kinetic energy bound.}
We first show that, for every $\bw\in\Rd$,
\begin{equation}\label{high}
 \sqrt{\rho(\bw)}\,
 \Big(\sum_j\lambda_j\big|\bD_{\bv}(\varphi_j/\sqrt\rho)(\bw)\big|^2\Big)^{1/2}
 \leq \Sigma(\bw)+Cf(\bw)\sqrt{\rho(\bw)} ,
\end{equation}
where $C$ depends only on $d$. By the product rule,
\[
 (\bD_{\bv}\varphi_j)(\bw)
 =\sqrt{\rho(\bw)}\,\bD_{\bv}(\varphi_j/\sqrt\rho)(\bw)
 -i\varphi_j(\bw)\,\frac{(\bnabla\sqrt\rho)(\bw)}{\sqrt{\rho(\bw)}} .
\]
By \eqref{orth}, the two terms are orthogonal with respect to the weights
$\lambda_j$. Hence
\[
 \sum_j\lambda_j|(\bD_{\bv}\varphi_j)(\bw)|^2
 =\rho(\bw)\sum_j\lambda_j\big|\bD_{\bv}(\varphi_j/\sqrt\rho)(\bw)\big|^2
 +|(\bnabla\sqrt\rho)(\bw)|^2 ,
\]
and it suffices to show that
\begin{equation}\label{gradbound}
 \Big(\sum_j\lambda_j|(\bD_{\bv}\varphi_j)(\bw)|^2\Big)^{1/2}
 \leq \Sigma(\bw)+Cf(\bw)\sqrt{\rho(\bw)} .
\end{equation}

The first identity in \eqref{pu} and its gradient with respect to $\bw$ give
\[
 \int_0^\infty\eta_t(\bw)^2\dt=1,\qquad
 \int_0^\infty\eta_t(\bw)(\bnabla\eta_t)(\bw)\dt=0 .
\]
Since
\[
 \bD_{\bv}(\eta_t\varphi_j)(\bw)
 =\eta_t(\bw)(\bD_{\bv}\varphi_j)(\bw)-i\varphi_j(\bw)(\bnabla\eta_t)(\bw) ,
\]
it follows that
\[
 (\bD_{\bv}\varphi_j)(\bw)
 =\int_0^\infty\eta_t(\bw)\,\bD_{\bv}(\eta_t\varphi_j)(\bw)\dt
 =\mathbf X_j(\bw)-\mathbf Y_j(\bw)
\]
with
\begin{align*}
 \mathbf X_j(\bw)&=\int_0^\infty\eta_t(\bw)
  \big[(\bD_{\bv}+tQ_t(\bq))(\eta_t\varphi_j)\big](\bw)\dt,\\
 \mathbf Y_j(\bw)&=\int_0^\infty\eta_t(\bw)\,t
  \big[Q_t(\bq)(\eta_t\varphi_j)\big](\bw)\dt .
\end{align*}
By the triangle inequality it suffices to show that
\begin{equation}\label{XY}
 \Big(\sum_j\lambda_j|\mathbf X_j(\bw)|^2\Big)^{1/2}\leq\Sigma(\bw),\quad
 \Big(\sum_j\lambda_j|\mathbf Y_j(\bw)|^2\Big)^{1/2}
 \leq Cf(\bw)\sqrt{\rho(\bw)} .
\end{equation}
The first bound follows from the Cauchy--Schwarz inequality in $t$, since
\[
 |\mathbf X_j(\bw)|^2\leq\int_0^\infty\eta_t(\bw)^2\dt
 \int_0^\infty\big|\big[(\bD_{\bv}+tQ_t(\bq))(\eta_t\varphi_j)\big](\bw)
 \big|^2\dt ,
\]
where the first factor equals one.

For the second bound we insert the kernel of $Q_t(\bq)$ and obtain
\[
 \mathbf Y_j(\bw)=\int_0^\infty\!\dt\int_{\Rd}d\bu\,
 \eta_t(\bw)\eta_t(\bu)\,t^{d+1}e^{i\Phi(\bw,\bu)}
 \bk_{\bq}(t(\bw-\bu))\,\varphi_j(\bu) .
\]
Since $\sum_j\lambda_j|\varphi_j(\bu)|^2=\rho(\bu)$, Minkowski's inequality
gives
\[
 \Big(\sum_j\lambda_j|\mathbf Y_j(\bw)|^2\Big)^{1/2}
 \leq\int_{\Rd}d\bu\int_0^\infty\!\dt\,
 |\eta_t(\bw)\eta_t(\bu)|\,t^{d+1}|\bk_{\bq}(t(\bw-\bu))|\sqrt{\rho(\bu)} .
\]
As $\eta$ is supported in $[1/2,2]$, the integrand vanishes unless
$f(\bw)/2\leq t\leq2f(\bw)$ and $f(\bu)\leq2t\leq4f(\bw)$. In this case
$\sqrt{\rho(\bu)}\leq2^d\sqrt{\rho(\bw)}$, since $f=c\rho^{1/d}$. Moreover,
$\int_0^\infty|\eta_t(\bw)\eta_t(\bu)|\,dt/t\leq1$ by the Cauchy--Schwarz
inequality and \eqref{pu}. Hence the right side is at most
\[
 2^{d+1}f(\bw)\sqrt{\rho(\bw)}\int_{\Rd}\;\sup_{f(\bw)/2\leq t\leq2f(\bw)}
 t^d|\bk_{\bq}(t(\bw-\bu))|\,d\bu .
\]
By Theorem~\ref{momentum}\textup{(i)} with $N=2$, the supremum is bounded by
\[
 Cf(\bw)\,|\bw-\bu|^{1-d}\big(1+f(\bw)|\bw-\bu|/2\big)^{-2} .
\]
The substitution
$\bu=\bw+\ba/f(\bw)$ shows that the integral is at most
\[
 C\int_{\Rd}|\ba|^{1-d}(1+|\ba|/2)^{-2}\,d\ba ,
\]
which is finite and depends only on $d$. This proves \eqref{XY}, hence
\eqref{gradbound} and \eqref{high}.

\emph{Circulation around the triangle.}
If $\sqrt\rho$ falls below $R/2$ on the boundary, apply
Cauchy--Schwarz on an arc along which $\sqrt\rho$ goes from $R$ to
$R/2$ while staying between these values. Since $h(\tri)\leq2$,
\[
 R^2h(\tri)\leq 2R^2\leq 8\perim\int_{\partial\tri}
       \one_{\{R/2\leq\sqrt\rho\leq R\}}|\bnabla\sqrt\rho|^2 .
\]
Otherwise $\sqrt\rho\geq R/2$ on $\partial\tri$. For almost every
$R/4<s<R/2$, the level set $\sqrt\rho=s$ in $\tri$ consists of
finitely many smooth closed curves $\Gamma$ (Figure~\ref{fig:triangle}).
In an oriented orthonormal basis $\be_1,\be_2$ of the plane,
Stokes' theorem gives
\begin{equation}\label{stokes}
 \oint_{\partial\tri}\bv\cdot d\bw
 =\int_{\tri\cap\{\sqrt\rho>s\}}\be_1\cdot\bnu\,\be_2
  -\sum_\Gamma\oint_\Gamma\bv\cdot d\bw ,
\end{equation}
with the boundary orientations of $\tri\cap\{\sqrt\rho>s\}$.

Parametrize each $\Gamma$ by arc length $\bw(\tau)$, $0\leq\tau\leq L$,
and put
\[
 \psi_j(\tau)=\exp\Big(-i\int_0^\tau
       \bv(\bw(t))\cdot\bw'(t)\,dt\Big)
       \frac{\varphi_j}{\sqrt\rho}(\bw(\tau)).
\]
Since $\sum_j\lambda_j|\psi_j(0)|^2=1$ and
$|\psi_j'(\tau)|\leq|\bD_{\bv}(\varphi_j/\sqrt\rho)(\bw(\tau))|$,
the triangle inequality gives
\[
 \abs{1-e^{i\oint_\Gamma\bv\cdot d\bw}}
 =\Big(\sum_j\lambda_j|\psi_j(L)-\psi_j(0)|^2\Big)^{1/2}
 \leq\int_\Gamma\Big(\sum_j\lambda_j|\bD_{\bv}(\varphi_j/\sqrt\rho)|^2\Big)^{1/2}.
\]
Exponentiating \eqref{stokes} and using
$|\be_1\cdot\bnu\,\be_2|\leq|\bnu|$ gives
\[
 h(\tri)\leq\int_{\tri\cap\{\sqrt\rho>s\}}|\bnu|
 +\int_{\tri\cap\{\sqrt\rho=s\}}
   \Big(\sum_j\lambda_j|\bD_{\bv}(\varphi_j/\sqrt\rho)|^2\Big)^{1/2}.
\]
Integrate against $s\,ds$ from $R/4$ to $R/2$. Since
$\int_{R/4}^{R/2}s\,ds=3R^2/32$ and the component of $\bnabla\sqrt\rho$ in the
plane of $\tri$ has modulus at most $|\bnabla\sqrt\rho|$, the planar
coarea formula gives
\[
 \begin{split}
 \frac{3R^2}{32}\,h(\tri)\leq{}&\frac{3R^2}{32}
   \int_{\tri}\one_{\{\sqrt\rho\geq R/4\}}|\bnu|\\
 &+\int_{\tri}\one_{\{R/4\leq\sqrt\rho\leq R/2\}}
   \sqrt\rho\,|\bnabla\sqrt\rho|
   \Big(\sum_j\lambda_j|\bD_{\bv}(\varphi_j/\sqrt\rho)|^2\Big)^{1/2} .
 \end{split}
\]
We bound the last integrand by \eqref{high} and obtain \eqref{loop}.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.15,>=stealth,
  orient/.style={postaction={decorate},decoration={markings,#1}}]
 \coordinate (X) at (0,0);
 \coordinate (Z) at (5,0.4);
 \coordinate (Y) at (2.2,3.4);
 \def\holeA{plot[smooth cycle,tension=0.8] coordinates
   {(1.45,0.95) (2.0,1.5) (2.7,1.35) (2.6,0.75) (2.0,0.6)}}
 \def\holeB{plot[smooth cycle,tension=0.8] coordinates
   {(2.8,2.0) (3.05,2.15) (3.3,1.95) (3.15,1.65) (2.85,1.7)}}
 \fill[gray!18,even odd rule] (X)--(Z)--(Y)--cycle \holeA \holeB;
 \draw[thick,orient={mark=at position 0.2 with {\arrow{>}},
   mark=at position 0.55 with {\arrow{>}},
   mark=at position 0.86 with {\arrow{>}}}]
   (X)--(Z)--(Y)--cycle;
 \draw[orient={mark=at position 0.3 with {\arrow{>}}}] \holeA;
 \draw[orient={mark=at position 0.3 with {\arrow{>}}}] \holeB;
 \fill (X) circle (1.2pt) node[below left] {$\bx$};
 \fill (Z) circle (1.2pt) node[below right] {$\bz$};
 \fill (Y) circle (1.2pt) node[above] {$\by$};
 \node[font=\scriptsize] at (2.08,1.05) {$\sqrt\rho<s$};
 \node at (1.55,1.6) {$\Gamma$};
 \node at (2.5,2.02) {$\Gamma$};
 \node[font=\small] at (3.65,0.85) {$\sqrt\rho>s$};
 \node[font=\small,below] at (2.6,0.15)
   {$\sqrt\rho\geq R/2$ on $\partial\tri$};
\end{tikzpicture}
\caption{The shaded set $\tri\cap\{\sqrt\rho>s\}$ in \eqref{stokes}
induces the indicated orientations on $\partial\tri$ and the level
curves $\Gamma$.}
\label{fig:triangle}
\end{figure}

\section{Decomposition in momentum space}\label{app:momentum}

In this appendix we prove Theorem~\ref{momentum}. The kernels $k_g$ are
defined in Step~2 of Section~\ref{sec:main}. All cutoffs below are chosen
once for each dimension $d\geq2$, so that constants may depend on them.

Choose smooth radial functions
\[
 \chi,\zeta:\Rd\to[0,1],\qquad \chi^2+\zeta^2=1,\qquad
 \chi(\bp)=\begin{cases}0,&|\bp|\leq2,\\ 1,&|\bp|\geq3,\end{cases}
\]
and define the vector field $\bq$ by
\[
 \bp+\bq(\bp)=\chi(\bp)\,\bp\,\sqrt{(1-|\bp|^{-2})_+}\,.
\]
It is real and equal to $\bp$ times a radial function, does not depend on
$\delta$, and is smooth since $\chi=0$ on $|\bp|\leq2$. Moreover, $|\bp+\bq(\bp)|^2=\chi(\bp)^2(|\bp|^2-1)$.

\begin{lemma}\label{kernellemma}
The kernel $\bk_{\bq}$ is an integrable function, continuous on
$\Rd\setminus\{0\}$, and for all $\bx\neq0$ and $N\geq0$,
\[
 |\bk_{\bq}(\bx)|\leq C_N|\bx|^{1-d}(1+|\bx|)^{-N},
 \tag{\ref{tail}}
\]
where $C_N$ depends only on $d$ and $N$. Moreover,
$\bk_{\bq}(\bx)\parallel\bx$ for all $\bx\neq0$.
\end{lemma}

\begin{proof}
We first show that for every multi-index $\alpha$,
\[
 |\partial^\alpha\bq(\bp)|\leq C_\alpha(1+|\bp|)^{-1-|\alpha|} .
\]
Since $\bq$ is smooth, the bound holds on bounded sets and it suffices to
consider $|\bp|\geq3$. There $\chi=1$ and
\[
 \bq(\bp)=\bp\Big(\sqrt{1-|\bp|^{-2}}-1\Big)
 =-\frac{\bp}{|\bp|^2}\,\Big(1+\sqrt{1-|\bp|^{-2}}\Big)^{-1} .
\]
The first factor is smooth and homogeneous of degree $-1$. The second is
a smooth function of $|\bp|^{-2}\in[0,1/9]$, so its derivatives of order
$|\alpha|$ are $O(|\bp|^{-|\alpha|})$. The bound follows by the product
rule.

Next we decompose $\bq$ dyadically. Let $\omega\in C_c^\infty(\Rd)$ be
radial and supported in $1/2\leq|\bp|\leq2$, with
$\sum_{n\in\mathbb Z}\omega(2^{-n}\bp)=1$ for $\bp\neq0$. For
$L=1,2,4,\dots$ put $\bq_L(\bp)=\omega(\bp/L)\bq(\bp)$, and let
$\bq_0=\bq-\sum_{L\geq1}\bq_L$. Then $\bq_0$ is smooth and supported in
$|\bp|\leq1$. Its kernel is a Schwartz function and satisfies
\eqref{tail}, since $(1+|\bx|)^{1-d}\leq|\bx|^{1-d}$. For $L\geq1$ the substitution $\bp=L\bu$ gives
\[
 \bk_{\bq_L}(\bx)=L^{d-1}\bK_L(L\bx),\qquad
 \bK_L(\by)=(2\pi)^{-d}\int_{\Rd} e^{i\bu\cdot\by}\,\omega(\bu)\,L\bq(L\bu)\,d\bu .
\]
On the support of $\omega$, the derivatives of $L\bq(L\bu)$ of order
$|\alpha|$ are bounded by
$C_\alpha L^{1+|\alpha|}(1+L|\bu|)^{-1-|\alpha|}\leq
C_\alpha|\bu|^{-1-|\alpha|}$, uniformly in $L$. Integrating by parts, we
obtain $|\bK_L(\by)|\leq C_m(1+|\by|)^{-m}$ for every $m$, that is,
\[
 |\bk_{\bq_L}(\bx)|\leq C_mL^{d-1}(1+L|\bx|)^{-m} .
\]

We sum this bound over $L$ with $m=N+d$. If $|\bx|\leq1$, then
\[
 \sum_{L\geq1}|\bk_{\bq_L}(\bx)|
 \leq C_m\sum_{L\leq|\bx|^{-1}}L^{d-1}
  +C_m|\bx|^{-m}\sum_{L>|\bx|^{-1}}L^{d-1-m}
 \leq C|\bx|^{1-d} ,
\]
since both sums are geometric, with $d-1>0$ and $d-1-m<0$. If $|\bx|>1$,
then
\[
 \sum_{L\geq1}|\bk_{\bq_L}(\bx)|
 \leq C_m|\bx|^{-m}\sum_{L\geq1}L^{d-1-m}
 \leq C|\bx|^{-N-d}\leq C|\bx|^{1-d}(1+|\bx|)^{-N} .
\]
The series converges uniformly on compact subsets of
$\Rd\setminus\{0\}$, so its sum is continuous there. It also converges in
$L^1(\Rd)$, since $\|\bk_{\bq_L}\|_1=L^{-1}\|\bK_L\|_1\leq CL^{-1}$. As
$\bq=\bq_0+\sum_{L\geq1}\bq_L$ in the sense of tempered distributions,
$\bk_{\bq}=\bk_{\bq_0}+\sum_{L\geq1}\bk_{\bq_L}$ is an integrable function and
satisfies \eqref{tail}.

For the last assertion, let $\bQ$ be an orthogonal matrix. Since $\bq$
is $\bp$ times a radial function, $\bq(\bQ\bp)=\bQ\bq(\bp)$, and hence
$\bk_{\bq}(\bQ\bx)=\bQ \bk_{\bq}(\bx)$ for $\bx\neq0$. For fixed $\bx\neq0$
take $\bQ=2|\bx|^{-2}\,\bx\otimes\bx-\one$. Then $\bQ\bx=\bx$, so that
$\bk_{\bq}(\bx)=\bQ \bk_{\bq}(\bx)$, which means
$\bk_{\bq}(\bx)=|\bx|^{-2}\big(\bx\cdot \bk_{\bq}(\bx)\big)\bx$.
\end{proof}

Next, for dyadic $0<\delta\leq1/8$ take
\[
 g_\pm(\bp)=\zeta(\bp)\,\sqrt{\frac{
   \sqrt{(|\bp|^2-1)^2+\delta^2\, b\big((|\bp|^2-1)/\delta\big)^2}
   \pm(|\bp|^2-1)}{2}}\,,
\]
where $0\leq b\in C_c^\infty(-1,1)$ equals one near zero. The numerator is
positive if $\pm(|\bp|^2-1)>0$ and also near $|\bp|=1$. If
$\pm(|\bp|^2-1)<0$, then eliminating the inner square root from the
numerator gives
\[
 g_\pm(\bp)=\frac{\zeta(\bp)\,\delta\,b\big((|\bp|^2-1)/\delta\big)}
   {\sqrt{2\sqrt{(|\bp|^2-1)^2+\delta^2\, b\big((|\bp|^2-1)/\delta\big)^2}
   \mp2(|\bp|^2-1)}}\,,
\]
where the denominator is positive. Hence $g_\pm$ is smooth. Moreover,
\begin{align*}
 g_+(\bp)^2-g_-(\bp)^2&=\zeta(\bp)^2(|\bp|^2-1),\\
 g_-(\bp)^2&=(1-|\bp|^2)_++O(\delta)\one_{\{||\bp|^2-1|\leq\delta\}}.
\end{align*}
Since $\chi^2+\zeta^2=1$, the first identity and the formula for
$|\bp+\bq(\bp)|^2$ give
\[
 |\bp|^2-1=|\bp+\bq(\bp)|^2+g_+(\bp)^2-g_-(\bp)^2 .
\]
The set where $\big||\bp|^2-1\big|\leq\delta$ has volume $O(\delta)$, so the
second identity gives
\[
 (2\pi)^{-d}\int_{\Rd}g_-^2\leq L_d+C\delta^2 .
\]
These are \eqref{split} and \eqref{volume} with $g_\pm$ in place of the
$g_i$. Both are preserved if $g_\pm$ are cut into pieces whose squares add
up to $g_\pm^2$. We cut them into dyadic shells around the unit sphere and
then into angular caps, as in Figure~\ref{fig:split}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=stealth]
 \begin{scope}[scale=1.3]
  \fill[gray!14] (0,0) -- (3,0) arc (0:90:3) -- cycle;
  \fill[gray!36] (0,0) -- (1,0) arc (0:90:1) -- cycle;
  \draw (2,0) arc (0:90:2);
  \draw (3,0) arc (0:90:3);
  \draw[very thick] (1,0) arc (0:90:1);
  \draw[->] (0,0) -- (3.75,0) node[below,font=\scriptsize] {$|\bp|$};
  \draw[->] (0,0) -- (0,3.6);
  \foreach \r in {1,2,3} \node[below,font=\scriptsize] at (\r,0) {$\r$};
  \draw[dashed] (35:0.82) arc (35:55:0.82) -- (55:1.18) arc (55:35:1.18) -- cycle;
  \node[font=\tiny,anchor=south west,inner sep=1pt] at (45:1.18) {(b)};
  \node[font=\tiny] at (0.49,0.26) {$-g_-(\bp)^2$};
  \node[font=\scriptsize] at (20:1.53) {$g_+(\bp)^2$};
  \node[font=\scriptsize] at (0.68,2.53) {$|\bp+\bq(\bp)|^2$};
  \node[font=\scriptsize] at (0.95,2.21) {${}+g_+(\bp)^2$};
  \node[font=\scriptsize] at (57:3.6) {$|\bp+\bq(\bp)|^2$};
  \node[font=\small] at (1.6,-0.75) {(a)};
 \end{scope}
 \begin{scope}[shift={(5.45,2.1)},yscale=0.85]
  \def\W{5.6}
  \fill[gray!14] (0,0.25) rectangle (\W,2);
  \fill[gray!36] (0,-0.25) rectangle (\W,-2);
  \fill[gray!25] (0,-0.25) rectangle (\W,0.25);
  \foreach \y in {0.25,0.5,1,2} {\draw (0,\y) -- (\W,\y); \draw (0,-\y) -- (\W,-\y);}
  \draw[very thick] (0,0) -- (\W,0);
  \foreach \k in {1,...,7} \draw (\k*\W/8,-0.25) -- (\k*\W/8,0.25);
  \foreach \k in {1,...,5}
   {\draw (\k*\W/6,0.25) -- (\k*\W/6,0.5); \draw (\k*\W/6,-0.25) -- (\k*\W/6,-0.5);}
  \foreach \k in {1,2,3}
   {\draw (\k*\W/4,0.5) -- (\k*\W/4,1); \draw (\k*\W/4,-0.5) -- (\k*\W/4,-1);}
  \foreach \k in {1,2}
   {\draw (\k*\W/3,1) -- (\k*\W/3,2); \draw (\k*\W/3,-1) -- (\k*\W/3,-2);}
  \draw[very thick] (\W/4,0.5) rectangle (\W/2,1);
  \draw[decorate,decoration={brace,amplitude=2.5pt}]
   (\W/4,1.06) -- (\W/2,1.06) node[midway,above=1pt,font=\scriptsize] {$\sqrt\ell$};
  \draw[decorate,decoration={brace,amplitude=2pt}]
   (\W/2+0.06,1) -- (\W/2+0.06,0.5) node[midway,right=1pt,font=\scriptsize] {$\asymp\ell$};
  \draw[->] (\W+0.25,-2.1) -- (\W+0.25,2.25) node[above,font=\scriptsize] {$|\bp|^2-1$};
  \foreach \y/\t in {0.25/\delta,0.5/2\delta,1/4\delta,2/8\delta}
   {\draw (\W+0.2,\y) -- (\W+0.3,\y) node[right,font=\tiny] {$\t$};
    \draw (\W+0.2,-\y) -- (\W+0.3,-\y) node[right,font=\tiny] {$-\t$};}
  \draw (\W+0.2,0) -- (\W+0.3,0) node[right,font=\tiny] {$0$};
  \node[font=\scriptsize] at (5*\W/6,1.5) {$\sigma_i=+1$};
  \node[font=\scriptsize] at (5*\W/6,-1.5) {$\sigma_i=-1$};
  \node[font=\small] at (\W/2,-2.65) {(b)};
 \end{scope}
\end{tikzpicture}
\caption{The decomposition \eqref{split}. (a) The indicated terms give
$|\bp|^2-1$ outside the band $\big||\bp|^2-1\big|<\delta$. (b) Near the unit sphere
the vertical variable is $|\bp|^2-1$ and the horizontal variable
is angular. Both signs occur in the central band. The supports
overlap slightly.}
\label{fig:split}
\end{figure}

\begin{lemma}\label{caplemma}
Let $0<\delta\leq1/8$ be dyadic. Then there are real
$g_1,\dots,g_M\in C_c^\infty(\Rd)$ and signs $\sigma_i=\pm1$ with
\[
 \sum_{\substack{1\leq i\leq M\\ \sigma_i=1}}g_i^2=g_+^2,\qquad
 \sum_{\substack{1\leq i\leq M\\ \sigma_i=-1}}g_i^2=g_-^2,
\]
and for each $g_i$ a dyadic scale $\delta\leq\ell\leq1$ and a unit vector
$\be$ such that for all $\ba\in\Rd$ and $N\geq0$,
\[
 |k_{g_i}(\ba)|\leq C_N\sqrt\ell\,\det\bS\,(1+|\bS\ba|)^{-N},
 \quad \bS=\ell\,\be\otimes\be+\sqrt\ell\,(\one-\be\otimes\be).
 \tag{\ref{cap}}
\]
At most $C\ell^{-(d-1)/2}$ of the $g_i$ have the same scale $\ell$. The
constants $C$ and $C_N$ depend only on $d$ and $N$.
\end{lemma}

\begin{proof}
Choose $\omega_0,\omega_1\in C_c^\infty(\R)$ with $\omega_0$ supported in
$|\tau|\leq1$, $\omega_1$ supported in $1/2\leq|\tau|\leq2$ and
$\omega_0(\tau)^2+\sum_{n\geq0}\omega_1(2^{-n}\tau)^2=1$ for all
$\tau\in\R$. With $\tau=(|\bp|^2-1)/\delta$ and $\ell=2^n\delta$ this gives
\[
 \omega_0\Big(\frac{|\bp|^2-1}\delta\Big)^2
 +\sum_{\ell=\delta,2\delta,4\delta,\dots}
  \omega_1\Big(\frac{|\bp|^2-1}\ell\Big)^2=1 .
\]
The first term is the band around the unit sphere, to which we assign the
scale $\ell=\delta$. The others are the shells.

Consider first the shells with $\ell\geq1/4$. There
$\big||\bp|^2-1\big|\geq1/8\geq\delta$, so the term with $b$ vanishes and
$g_\pm(\bp)=\zeta(\bp)\sqrt{\max\{\pm(|\bp|^2-1),0\}}$. Hence the
functions
\[
 g_\pm(\bp)\,\omega_1\Big(\frac{|\bp|^2-1}\ell\Big),\qquad
 \ell=\tfrac14,\tfrac12,1,\dots,16,
\]
belong to $C_c^\infty(\Rd)$ and do not depend on $\delta$. For $\ell>16$ these
products vanish, since $|\bp|\leq3$ on the support of $\zeta$. We take the
functions above as the first of the $g_i$ and assign to them the scale $1$ and
any $\be$. Since $\bS=\one$ for $\ell=1$ and their kernels are Schwartz
functions, \eqref{cap} holds.

Now let $\delta\leq\ell\leq1/8$. Let $\mathcal C_\ell$ be a maximal set of
unit vectors with mutual distances at least $\sqrt\ell$. It has at most
$C\ell^{-(d-1)/2}$ elements, and at most $C$ of them lie in any ball of
radius $3\sqrt\ell$, see Figure~\ref{fig:caps}. Take $\vartheta\in C_c^\infty(\Rd)$ with values in
$[0,1]$, equal to one on $|\bu|\leq2$ and supported in $|\bu|\leq3$, and for
$\be\in\mathcal C_\ell$ put
\[
 \vartheta_{\be}(\bp)=\frac{\vartheta\big((\bp-\be)/\sqrt\ell\big)}
  {\sqrt{\sum_{\be'\in\mathcal C_\ell}
   \vartheta\big((\bp-\be')/\sqrt\ell\big)^2}}\,,\qquad
 \big||\bp|^2-1\big|\leq2\ell .
\]
The sum under the root is at least one. Indeed, by maximality some
$\be'\in\mathcal C_\ell$ satisfies $\big|\bp/|\bp|-\be'\big|\leq\sqrt\ell$, and
$\big||\bp|-1\big|\leq2\ell\leq\sqrt\ell$, so that
$|\bp-\be'|\leq2\sqrt\ell$. Thus the $\vartheta_{\be}$ are smooth with
$\sum_{\be\in\mathcal C_\ell}\vartheta_{\be}^2=1$. In addition to the
functions $g_\pm(\bp)\,\omega_1((|\bp|^2-1)/\ell)$ with $\ell\geq1/4$ chosen
above, we take as $g_i$ the functions
\[
 g_\pm(\bp)\,\omega_1\Big(\frac{|\bp|^2-1}\ell\Big)\vartheta_{\be}(\bp),
 \qquad
 g_\pm(\bp)\,\omega_0\Big(\frac{|\bp|^2-1}\delta\Big)\vartheta_{\be}(\bp),
\]
with $\delta\leq\ell\leq1/8$, $\be\in\mathcal C_\ell$ in the first case and
$\ell=\delta$, $\be\in\mathcal C_\delta$ in the second. The squares of all
$g_i$ add up as claimed, with $\sigma_i=\pm1$ for the pieces of $g_\pm$, and
the number of pieces at each scale is as claimed.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=stealth]
 % the unit sphere has radius 3.1, l=1/16
 \begin{scope}
  \def\S{3.1}
  \def\shell{(8:0.9354*\S) arc (8:172:0.9354*\S) -- (172:1.0607*\S)
    arc (172:8:1.0607*\S) -- cycle}
  \fill[gray!14] \shell;
  \begin{scope}
   \clip (0,\S) circle (0.75*\S);
   \fill[gray!42] \shell;
  \end{scope}
  \draw[thick] (8:\S) arc (8:172:\S);
  \draw[dashed] (0,\S) circle (0.5*\S);
  \draw[dashed] (0,\S) circle (0.75*\S);
  \draw[->] (0,\S) -- +(125:0.5*\S)
   node[pos=0.62,left=1pt,font=\scriptsize] {$2\sqrt\ell$};
  \draw[->] (0,\S) -- +(65:0.75*\S)
   node[pos=0.84,right=1pt,font=\scriptsize] {$3\sqrt\ell$};
  \foreach \c in {15,31,55,70,90,107,129,145,164} \fill (\c:\S) circle (1.5pt);
  \node[font=\scriptsize] at (90:0.87*\S) {$\be$};
  \begin{scope}[shift={(154.5:-0.4)}]
   \draw[<->] (145:\S) -- (164:\S)
    node[midway,below right=-2pt,font=\scriptsize] {$\geq\sqrt\ell$};
  \end{scope}
  \draw[densely dotted] (23:1.05*\S) -- (23:0.86*\S);
  \draw (23:1.05*\S) -- (31:\S);
  \fill (23:1.05*\S) circle (1.1pt);
  \fill (23:\S) circle (1.1pt);
  \node[font=\scriptsize] at (23:1.12*\S) {$\bp$};
  \node[font=\scriptsize] at (22:0.76*\S) {$\bp/|\bp|$};
  \node[font=\scriptsize] at (33:0.87*\S) {$\be'$};
 \end{scope}
\end{tikzpicture}
\caption{The choice of $\mathcal C_\ell$ and the support of
$\vartheta_{\be}$, drawn for $d=2$ and $\ell=1/16$. The large dots on the unit
sphere are the points of $\mathcal C_\ell$, and the shell
$\big||\bp|^2-1\big|\leq2\ell$ is shaded. The function $\vartheta_{\be}$ is
supported in the darker part, where $|\bp-\be|\leq3\sqrt\ell$, and
$\vartheta((\bp-\be)/\sqrt\ell)=1$ inside the smaller circle. Each $\bp$ in
the shell has distance at most $2\sqrt\ell$ from some
$\be'\in\mathcal C_\ell$.}
\label{fig:caps}
\end{figure}

It remains to prove \eqref{cap} for the $g_i$ with a factor
$\vartheta_{\be}$. We substitute $\bp=\be+\bS\bu$.

\begin{claim}
For each $g_i$ with a factor $\vartheta_{\be}$, the function
$\bu\mapsto\ell^{-1/2}g_i(\be+\bS\bu)$ is supported in $|\bu|\leq23$. Its
derivatives of each order are bounded by constants that depend only on $d$ and
the order.
\end{claim}

\begin{proof}[Proof of the claim]
Put
\[
 P(\bu)=\frac{|\bp|^2-1}\ell
 =2\bu\cdot\be+|\bu-(\bu\cdot\be)\be|^2+\ell(\bu\cdot\be)^2 .
\]
On the support of $g_i$ we have $|P(\bu)|\leq2$ and
\[
 \Big|\frac{\bp-\be}{\sqrt\ell}\Big|
 =\big|\sqrt\ell\,(\bu\cdot\be)\be+\bu-(\bu\cdot\be)\be\big|\leq3 .
\]
Hence $|\bu-(\bu\cdot\be)\be|\leq3$ and
$\ell|\bu\cdot\be|\leq3\sqrt\ell\leq3/2$. Therefore
$\frac12|\bu\cdot\be|\leq|(2+\ell\,\bu\cdot\be)\,\bu\cdot\be|\leq|P(\bu)|+9\leq11$,
so that $|\bu\cdot\be|\leq22$ and $|\bu|\leq23$. On this set, all derivatives of $P(\bu)$ and
of $(\bp-\be')/\sqrt\ell$ with respect to $\bu$ are uniformly bounded, and so
are those of the cutoffs $\omega_0(P(\bu))$, $\omega_1(P(\bu))$ and
$\vartheta_{\be}(\be+\bS\bu)$. For the remaining factor, note that
$\zeta=1$ on the support of $g_i$. If $\ell=\delta$, then
\[
 \ell^{-1/2}g_\pm(\be+\bS\bu)
 =\sqrt{\frac{\sqrt{P(\bu)^2+b(P(\bu))^2}\pm P(\bu)}2}\,,
\]
which is a smooth function of $P(\bu)$ independent of $\delta$, by the
argument given for $g_\pm$. If $\ell\geq2\delta$, then
$|P(\bu)|\geq1/2$ on the support of $g_i$, so
$\big||\bp|^2-1\big|\geq\delta$ and the term with $b$ vanishes. Then
$\ell^{-1/2}g_\pm(\be+\bS\bu)=\sqrt{\max\{\pm P(\bu),0\}}$, which is smooth
in $P(\bu)$ for $1/2\leq|P(\bu)|\leq2$.
\end{proof}

Finally, the substitution $\bp=\be+\bS\bu$ in the definition of $k_{g_i}$
gives
\[
 k_{g_i}(\ba)=(2\pi)^{-d}e^{i\be\cdot\ba}\sqrt\ell\,\det\bS
 \int_{\Rd}e^{i\bu\cdot\bS\ba}\,\ell^{-1/2}g_i(\be+\bS\bu)\,d\bu .
\]
By the claim and integration by parts, the integral is bounded by
$C_N(1+|\bS\ba|)^{-N}$. This proves \eqref{cap}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{momentum}]
Property (i) is Lemma~\ref{kernellemma}. Take the $g_i$ and $\sigma_i$ from
Lemma~\ref{caplemma}, which gives property (ii). Since the squares of the
$g_i$ with $\sigma_i=\pm1$ add up to $g_\pm^2$, \eqref{split} and
\eqref{volume} follow from the corresponding statements for $g_\pm$.
\end{proof}


\begin{thebibliography}{99}

\bibitem{CLT} M.A. Csirik, A. Laestadius, and E.I. Tellgren,
\textit{Thermodynamic limit for the magnetic uniform electron gas and
representability of density-current pairs}, J. Math. Phys. \textbf{65},
113301 (2024), \arxiv{2401.10885}.

\bibitem{DLL} J. Dolbeault, A. Laptev, and M. Loss,
\textit{Lieb--Thirring inequalities with improved constants},
J. Eur. Math. Soc. \textbf{10}, 1121--1126 (2008), \arxiv{0708.1165}.

\bibitem{Frank} R.L. Frank,
\textit{Cwikel's theorem and the CLR inequality},
J. Spectr. Theory \textbf{4}, 1--21 (2014), \arxiv{1206.3325}.

\bibitem{FHJN} R.L. Frank, D. Hundertmark, M. Jex, and P.T. Nam,
\textit{The Lieb--Thirring inequality revisited},
J. Eur. Math. Soc. \textbf{23}, 2583--2600 (2021), \arxiv{1808.09017}.

\bibitem{FLaW} R.L. Frank, A. Laptev, and T. Weidl,
\textit{Schr\"odinger Operators: Eigenvalues and Lieb--Thirring
Inequalities}, Cambridge Studies in Advanced Mathematics \textbf{200},
Cambridge University Press, 2022.

\bibitem{FLW} R.L. Frank, M. Loss, and T. Weidl,
\textit{P\'olya's conjecture in the presence of a constant magnetic field},
J. Eur. Math. Soc. \textbf{11}, 1365--1383 (2009), \arxiv{0710.1078}.

\bibitem{LT1} E.H. Lieb and W.E. Thirring,
\textit{Bound for the kinetic energy of fermions which proves the stability
of matter}, Phys. Rev. Lett. \textbf{35}, 687--689 (1975).

\bibitem{LT2} E.H. Lieb and W.E. Thirring,
\textit{Inequalities for the moments of the eigenvalues of the Schr\"odinger
Hamiltonian and their relation to Sobolev inequalities}, in: Studies in
Mathematical Physics, Princeton University Press, 269--303 (1976).

\bibitem{MP} M. M\u{a}ntoiu and R. Purice,
\textit{The magnetic Weyl calculus}, J. Math. Phys. \textbf{45},
1394--1417 (2004), \arxiv{math-ph/0401043}.

\bibitem{Nam} P.T. Nam, \textit{Lieb--Thirring inequality with
semiclassical constant and gradient error term}, J. Funct. Anal.
\textbf{274}, 1739--1746 (2018), \arxiv{1704.07188}.

\bibitem{Rumin} M. Rumin,
\textit{Balanced distribution-energy inequalities and related entropy bounds},
Duke Math. J. \textbf{160}, 567--597 (2011), \arxiv{1008.1674}.

\bibitem{SS} R. Seiringer and J.P. Solovej,
\textit{A simple approach to Lieb--Thirring type inequalities},
J. Funct. Anal. \textbf{285}, 110129 (2023), \arxiv{2303.04504}.

\bibitem{ST} S. Sen and E.I. Tellgren, \textit{A local tensor that
unifies kinetic energy density and vorticity in density functional
theory}, J. Chem. Phys. \textbf{149}, 144109 (2018), \arxiv{1805.06043}.

\end{thebibliography}
\end{document}